\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}\tableofcontents}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\PSH}{\operatorname{PSH}}

\DeclareMathOperator{\interior}{int}

\usepackage{tikz}
\title[Ohsawa--Takegoshi extension on bounded complete K\"ahler domains]{The Ohsawa--Takegoshi extension theorem on bounded complete K\"ahler domains}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 25, 2026}
\begin{document}
\begin{abstract}
We prove the Ohsawa--Takegoshi $L^2$ extension theorem on every bounded complete K\"ahler domain $D$ in $\mathbb{C}^n$, without assuming pseudoconvexity.
The theorem holds for every complex affine subspace $H$ and every plurisubharmonic weight, with a constant depending only on the diameter of $D$ and the codimension of $H$.
This answers a question of Ohsawa from 1995.
For the proof, we show that $D$ is contained in a pseudoconvex domain $G$ for which the set $G\setminus D$ is pluripolar.
All plurisubharmonic and all holomorphic functions on $D$ extend to $G$.
Hence $G$ is the envelope of holomorphy of $D$.
The main results are formalized in Lean~4.
\end{abstract}
\maketitle
\enlargethispage{4pt}
\papercontents
\section{Introduction}\label{sec:introduction}

The $L^2$ extension theorem of Ohsawa and Takegoshi \cite{OT87} holds on bounded pseudoconvex domains in $\C^n$.
By a theorem of Grauert \cite[Satz~7]{Gr56}, every pseudoconvex domain admits a complete K\"ahler metric, that is, a K\"ahler metric whose Riemannian distance is complete.
The converse fails: a punctured ball in $\C^n$, $n\ge2$, admits a complete K\"ahler metric but is not pseudoconvex.
Ohsawa \cite[p.~215]{Oh95} asked whether, on a bounded domain in $\C^n$ with a complete K\"ahler metric, every $L^2$ holomorphic function on a hyperplane section extends to an $L^2$ holomorphic function on the domain.
Xieping Wang \cite[Question~B]{XW23} stated the question for affine subspaces of every dimension and for plurisubharmonic weights, with a constant that depends only on the diameter and the codimension, as in the pseudoconvex case.
Chen, Wu and Wang \cite[Theorem~1.3]{CWW} proved this when the subspace is a point.
We answer both questions affirmatively.

\subsection{Results}\label{subsec:results}

We write $dV$ and $dV_H$ for the Lebesgue measures of $\C^n$ and of an affine subspace $H$, where $dV_H$ is the unit mass if $H$ is a point, and we read $\lvert f\rvert^2e^{-\varphi}$ as $0$ where $f=0$ and $\varphi=-\infty$.

\begin{theorem}\label{thm:extension}
Let $D\subset\C^n$, $n\ge1$, be a bounded complete K\"ahler domain, and let $H\subset\C^n$ be a complex affine subspace of codimension $k$, $1\le k\le n$.
Let $\varphi$ be a plurisubharmonic function on $D$, and let $f$ be a holomorphic function on $D\cap H$ with $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$.
Then there is a holomorphic function $F$ on $D$ with $F=f$ on $D\cap H$ and
\begin{equation}\label{eq:extension}
\int_D\lvert F\rvert^2e^{-\varphi}\,dV\le C\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H ,
\end{equation}
where the constant $C$ depends only on the diameter of $D$ and on $k$.
\end{theorem}

Every constant that is valid in \cref{fact:ot} for the diameter of $D$ and the codimension $k$ is valid here.
The case $\varphi=0$, $k=1$ answers the question of Ohsawa, and the full statement answers that of Xieping Wang \cite[Question~B]{XW23}.

\Cref{thm:extension} follows from a comparison of $D$ with a pseudoconvex domain.
For $n=1$, every domain is pseudoconvex, so we assume $n\ge2$.
We identify a K\"ahler metric with its K\"ahler form and put $d^c=\tfrac i2(\bar\partial-\partial)$, so that $dd^c=i\partial\bar\partial$.
Let $O\subset\C^n$ be an open set.
We extend a form on $O\cap D$ to $O$ by setting its coefficients equal to $0$ on $O\setminus D$.
If the extended coefficients are locally integrable on $O$, they define a current on $O$, the \emph{extension by zero} of the form.
Recall that a set is \emph{pluripolar} if it is contained in $\{v=-\infty\}$ for some plurisubharmonic function $v\not\equiv-\infty$ on $\C^n$; such a set has Lebesgue measure zero.

\begin{theorem}\label{thm:ambient}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain and $\omega$ a complete K\"ahler form on $D$.
Then there is a pseudoconvex domain $G$ with
\[
D\subset G\subset\interior\overline D
\]
and the following properties.
\begin{enumerate}
\item\label{it:amb-pluripolar} The set $G\setminus D$ is pluripolar.
\item\label{it:amb-current} The coefficients of $\omega$ are locally integrable in $G$, and the extension $\widetilde\omega$ of $\omega$ by zero is a closed positive current on $G$. On every open ball $B\subset G$, we have $\widetilde\omega=dd^c\psi$ for a plurisubharmonic function $\psi$ on $B$ that is smooth on $B\cap D$.
\item\label{it:amb-psh} Every plurisubharmonic function on $D$ extends to a plurisubharmonic function on $G$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:envelope}
Let $D\subset\C^n$, $n\ge2$, be a bounded complete K\"ahler domain.
Then there is exactly one pseudoconvex domain $G\supset D$ in $\C^n$ such that every holomorphic function on $D$ extends to a holomorphic function on $G$.
It is the domain of \cref{thm:ambient} for every complete K\"ahler form on $D$.
In particular, $D$ is pseudoconvex if and only if $G=D$.
\end{corollary}

The domain $G$ is the smallest pseudoconvex domain that contains $D$ (\cref{rem:minimal}), and it is the envelope of holomorphy of $D$ (\cref{subsec:proof-ambient}).
Since holomorphic functions on $D$ extend to $G$ and $G\setminus D$ has measure zero, $D$ and $G$ have the same Bergman space, and their Bergman kernels agree on $D\times D$ (\cref{cor:bergman}).
If $D$ is pseudoconvex, in particular if $D=\interior\overline D$ (Diederich and Pflug \cite[Theorem~1]{DP81}), then $G=D$ and \cref{thm:extension} is the theorem of Ohsawa and Takegoshi.

The examples of \cref{sec:examples} show the limits of these statements.
\begin{itemize}
\item The set $G\setminus D$ can be large: it can have positive $(2n-2)$-dimensional Hausdorff measure (\cref{ex:positive-volume}).
\item The domain $G$ can be smaller than $\interior\overline D$. The set $\interior\overline D\setminus G$ can have positive volume (\cref{ex:positive-volume}), and it can be nonempty even if $\interior\overline D\setminus D$ is a complex hypersurface (\cref{ex:cusp}).
\item The set $G\setminus D$ need not be complete pluripolar (\cref{rem:not-complete}).
\item Completeness of the metric is needed: for a bounded domain $D$ without a complete K\"ahler metric, \cref{thm:extension} can fail even if $\interior\overline D\setminus D$ is a compact pluripolar set (\cref{ex:slit}).
\end{itemize}

To our knowledge, \cref{thm:extension,thm:ambient} and \cref{cor:envelope} are new, except for the case of a point in \cref{thm:extension}.

\subsection{Method of proof}\label{subsec:method}

The standard proof of the theorem of Ohsawa and Takegoshi regularizes the weight and exhausts the domain by subdomains on which the $\bar\partial$-equation can be solved.
Chen, Wu and Wang \cite[p.~2]{CWW} wrote that this procedure breaks down in general on complete K\"ahler domains.
They proved the case in which $H$ is a point \cite[Theorem~1.3]{CWW}.
Using this case and its generalization to Stein manifolds \cite[Theorem~1.1]{XW23}, Chen, Wu and Wang \cite[Theorems~1.2 and~1.4]{CWW} and Xieping Wang \cite[Theorem~1.2]{XW23} showed that plurisubharmonic functions and closed positive currents extend across certain pluripolar sets.
We go in the opposite direction and do not solve a $\bar\partial$-equation on $D$.
We first prove that $D$ is the complement of a pluripolar set in a pseudoconvex domain $G$, and that plurisubharmonic functions on $D$ extend to $G$ (\cref{thm:ambient}).
\Cref{thm:extension} then follows from the theorem of Ohsawa and Takegoshi on $G$.
Indeed, the weight $\varphi$ extends to $G$ by \cref{thm:ambient}~\ref{it:amb-psh}, and the function $f$ extends to $G\cap H$ with the same norm by \cref{thm:ambient}~\ref{it:amb-current} (\cref{lem:continuation}).

The main part of the paper is the proof of \cref{thm:ambient}.
Its idea is to regard the K\"ahler form $\omega$ of the complete metric as a closed positive current on $D$ and to extend it by zero.
Put $U=\interior\overline D$.
On every open subset of $U$ on which this extension is a closed current, the complement of $D$ is pluripolar (\cref{lem:pluripolar-from-current}).
We therefore define $G$ as the largest open subset of $U$ with two properties (\cref{def:ambient}): (1) the extension of $\omega$ by zero is a closed current on it, and (2) all plurisubharmonic functions on $D$ extend to it.
Suppose that $G$ is not pseudoconvex.
We find a point $p\notin G$ and a ball about $p$ that has properties (1) and (2), which contradicts the choice of $G$.
The argument has three parts.

\emph{Completeness turns mass bounds into extension.}
Since $\omega$ is complete, there are functions $\chi_\nu\in C_c^\infty(D)$ with values in $[0,1]$ that converge to $1$ on $D$ and whose gradients, measured in the metric $\omega$, have length at most $2^{-\nu}$ (\cref{lem:cutoff}).
Let $B$ be a ball on which $\omega$ has finite mass, that is, $\int_{B\cap D}\omega\wedge\beta^{n-1}<\infty$ with $\beta=dd^c\lvert z\rvert^2$.
Then the Euclidean Dirichlet integrals $\int_B\lvert\nabla\chi_\nu\rvert^2\,dV$ tend to zero.
These cutoff functions give two extension results on $B$ (\cref{sec:cutoffs}).
First, $L^2$ holomorphic functions extend from $B\cap D$ to $B$.
Second, if $B\setminus D$ is pluripolar, then a plurisubharmonic function $u$ on $D$ extends to $B$ as soon as $\max(u,0)$ has finite Dirichlet integral on $B\cap D$.
Hence it suffices to show three things on a ball about $p$: the mass of $\omega$ is finite, the extension of $\omega$ by zero is closed, and the Dirichlet integral of $\max(u,0)$ is finite.

\emph{Masses near $p$ are bounded by masses in $G$.}
In $G$, the masses in question are locally finite by (1) and (2).
We transport this information to $p$ by Stokes' theorem.
Suppose first that $n=2$.
Let $T$ be a closed positive $(1,1)$-current near $p$, let $\theta$ be a cutoff function that is $1$ on a neighbourhood $N$ of $p$, and let $w\ge0$ be a plurisubharmonic function of class $C^2$ with $dd^cw\ge c\,\beta$ on $N$.
Then
\begin{equation}\label{eq:method-stokes}
c\int_NT\wedge\beta\le\int\theta\,dd^cw\wedge T=\int w\,dd^c\theta\wedge T\le C\int_{F_0}T\wedge\beta ,
\qquad F_0=\operatorname{supp}d\theta\cap\operatorname{supp}w .
\end{equation}
The mass of $T$ near $p$ is thus bounded by its mass on $F_0$, and the bound is useful if $F_0$ lies in $G$ (\cref{fig:method}).
We therefore need a plurisubharmonic function that is positive at $p$ and whose support leaves a neighbourhood of $p$ only through $G$.
The failure of pseudoconvexity provides it.
Since $G$ is not pseudoconvex, the function $-\log\delta_G$ is not plurisubharmonic, where $\delta_G$ is the distance to the complement of $G$.
Hence some family of analytic discs in $G$ comes arbitrarily close to the complement of $G$, while the boundaries of the discs stay away from it.
At a point $p$ of the complement that the discs reach in the limit, the contact gives a smooth function $q$ with $q(p)>0$ and $q<0$ on $\partial V\setminus G$ for a ball $V$ about $p$ (\cref{lem:contact}).
We take for $w$ a convex nondecreasing function of $q$.
For $n\ge3$, the function $q$ is strictly plurisubharmonic only on the \emph{two-planes} $L$ of an open set of directions, that is, on complex affine subspaces of complex dimension two.
We then apply \eqref{eq:method-stokes} on these planes and integrate over them.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.45cm,line cap=round]
  \begin{scope}
    \clip (-2.6,-2.25) rectangle (2.6,2.25);
    \fill[black!10] plot[domain=-2.6:2.6,samples=50] (\x,{0.35*\x*\x}) -- (2.6,2.3) -- (-2.6,2.3) -- cycle;
    \begin{scope}
      \clip plot[domain=-2.6:2.6,samples=50] (\x,{0.6-0.6*\x*\x}) -- (2.6,-2.3) -- (-2.6,-2.3) -- cycle;
      \fill[black!45,even odd rule] (0,0) circle (1.6) (0,0) circle (1.2);
    \end{scope}
    \draw[line width=1.1pt] plot[domain=-2.6:2.6,samples=50] (\x,{0.35*\x*\x});
    \draw[dashed] plot[domain=-2.3:2.3,samples=50] (\x,{0.6-0.6*\x*\x});
  \end{scope}
  \draw[very thin] (0,0) circle (1.6) (0,0) circle (1.2);
  \draw[thick] (0,0) circle (2);
  \draw (0,0) circle (0.3);
  \fill (0,0) circle (1.6pt);
  \node[below] at (0,-0.02) {\footnotesize$p$};
  \node at (0.47,-0.2) {\footnotesize$N$};
  \node at (0,-0.75) {$w>0$};
  \node at (0,-1.4) {$F_0$};
  \node at (0,0.9) {\footnotesize outside $G$};
  \node at (-2.2,-0.6) {$G$};
  \node[right] at (1.42,1.5) {$\partial V$};
  \node[right] at (1.72,-1.05) {\footnotesize$w=0$};
\end{tikzpicture}
\caption{The Stokes inequality on a two-plane $L$ (schematic).
The complement of $G$ (light grey) meets the set $\{w>0\}$, bounded by the dashed curve, only near $p$.
The cutoff function $\theta$ is $1$ inside the inner thin circle and $0$ outside the outer one.
The dark set $F_0=\operatorname{supp}d\theta\cap\operatorname{supp}w$ lies in $G$.
In the proof of \cref{lem:plane-estimates}, where $\delta>0$ is a level of $q$, the set $\{q>\delta\}$ takes the place of $\{w>0\}$, and $F_0=\operatorname{supp}d\theta\cap\{q\ge\delta\}$.}
\label{fig:method}
\end{figure}

\emph{The currents are defined only on $D$.}
We need \eqref{eq:method-stokes} on $D\cap L$, for the restriction of $\omega$ and for $dd^c(\max(u,0)^2)$ with $u$ restricted to $D\cap L$.
These currents are not defined on $L\setminus D$, so we apply Stokes' theorem only to functions $w$ that vanish near $L\setminus D$ on the support of $\theta$.
We obtain them by adding to $q-\delta$, for a small constant $\delta>0$, a small multiple of a regularization of a plurisubharmonic function with poles on the part of $L\setminus D$ where $q>0$, before we compose with a convex function that vanishes on $(-\infty,0]$.
A function with these poles exists only if this part of $L\setminus D$ is pluripolar, and this is the main step.
We prove it with the relative extremal functions of Bedford and Taylor \cite{BT82}, by a comparison of Monge--Amp\`ere masses in which the completeness of $\omega$ on $D\cap L$ enters once more.
The result is that $(L\setminus D)\cap V\cap\{q>0\}$ is pluripolar in $L$ for almost every plane $L$ in each of these directions (\cref{prop:localization,lem:translated-localization}).
In particular, $p\in U$.
As the multiple tends to zero, we obtain \eqref{eq:method-stokes} on $D\cap L$ for the absolutely continuous part of $T\wedge\beta$ on the left side, with constants that do not depend on $L$ (\cref{lem:plane-estimates}).
Integration over the planes gives the mass bounds on a ball about $p$, and a similar argument shows that the extension of $\omega$ by zero is closed there.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{The extension theorem on complete K\"ahler domains.}
Chen, Wu and Wang \cite[Theorem~1.3]{CWW} proved \cref{thm:extension} when $H$ is a point.
Xieping Wang \cite[Theorem~1.1]{XW23} proved extension from a point on relatively compact complete K\"ahler domains in Stein manifolds.
Wang Xu \cite[Theorem~1.3]{WX} proved, under curvature conditions, an optimal extension theorem on complete K\"ahler manifolds from compact submanifolds that are transverse zero sets of sections of vector bundles.
In a bounded domain of $\C^n$, such a submanifold is a finite set.

\emph{Complete K\"ahler metrics and pseudoconvexity.}
Grauert \cite[Satz~A]{Gr56} proved that the complement of a closed analytic subset of a pseudoconvex domain admits a complete K\"ahler metric.
Ohsawa \cite{Oh80b} proved that a domain with a complete K\"ahler metric is pseudoconvex if its boundary is of class $C^1$, and Diederich and Pflug \cite[Theorem~1]{DP81} proved this for domains $D$ with $D=\interior\overline D$.

\emph{The envelope of holomorphy.}
Grauert \cite[Satz~B]{Gr56} proved that a Reinhardt domain admits a complete K\"ahler metric with real-analytic coefficients if and only if it is a holomorphically convex Reinhardt domain with coordinate subspaces of codimension at least two removed.
Diederich and Pflug showed that the envelope of holomorphy of a bounded domain $D$ with a complete K\"ahler metric lies over $\interior\overline D$ \cite[proof of Theorem~3]{DP81}.
\Cref{cor:envelope} adds that it is a domain in $\C^n$ and differs from $D$ by a pluripolar set.

\emph{The set $\interior\overline D\setminus D$.}
Diederich and Forn\ae ss \cite[p.~331]{DF82} asked for the nature of the sets $\interior\overline D\setminus D$ for domains $D$ with a complete K\"ahler metric.
They studied real-analytic subvarieties \cite[Theorem~1]{DF82} and smooth submanifolds \cite[Theorem~1]{DF84} of real codimension at least three whose complements admit complete K\"ahler metrics.
By \cref{thm:ambient}, for bounded $D$ the set $\interior\overline D\setminus D$ is the union of the pluripolar set $G\setminus D$ and a relatively closed set whose complement in $\interior\overline D$ is pseudoconvex.

\emph{Extension of plurisubharmonic functions and of currents.}
Chen, Wu and Wang proved theorems of Hartogs type for plurisubharmonic functions across closed complete pluripolar sets \cite[Theorem~1.2]{CWW} and for closed positive $(1,1)$-currents \cite[Theorem~1.4]{CWW}, both by extension from a point.
With the corresponding theorem on Stein manifolds \cite[Theorem~1.1]{XW23}, Xieping Wang \cite[Theorem~1.2]{XW23} proved that plurisubharmonic functions extend across compact complete pluripolar subsets of domains in Stein manifolds of dimension at least two.
In a recent preprint, Chen and Yang \cite[Theorem~3.8]{CY} state that every plurisubharmonic function on the complement of a relatively closed pluripolar set in a bounded pseudoconvex domain in $\C^n$, $n\ge2$, extends to the envelope of holomorphy of that complement.
We cannot use this for part \ref{it:amb-psh} of \cref{thm:ambient}, because our proof needs parts \ref{it:amb-current} and \ref{it:amb-psh} before $G$ is known to be pseudoconvex.

\emph{Cutoff functions and capacity.}
The cutoff arguments of \cref{sec:cutoffs} are close to a proposition of Chen, Wu and Wang \cite[Proposition~2.6]{CWW} and to the functional capacity of Vigny \cite[Theorem~4.3]{Vi}.
For the complex Sobolev space $W^*$ of Dinh and Sibony \cite{DS06}, the sets of capacity zero are the pluripolar sets (Vigny \cite[Theorem~4.3 and Remark~4.8]{Vi}, Nguyen \cite[Corollary~6.6]{Ng26}).
\Cref{lem:pluripolar-from-current} is a statement of this type, because our cutoff functions show that the set in the lemma has capacity zero locally; our proof does not use these results.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:preliminaries} fixes conventions and states the cited theorems.
\Cref{sec:cutoffs} contains the cutoff arguments and \cref{sec:localization} the localization on a two-plane.
\Cref{sec:ambient} defines $G$ and derives the contact from a failure of pseudoconvexity.
\Cref{sec:contact} proves \cref{thm:ambient} and \cref{cor:envelope}, \cref{sec:extension} proves \cref{thm:extension} and contains consequences for the Bergman kernel (\cref{cor:bergman}), and \cref{sec:examples} contains the examples.
The main results are formalized in Lean~4 with Mathlib (\cref{sec:formalization}).

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra and Claude Fable~5.2.
The text, the Lean formalization, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research, chose the problem and the standards for publication, and edited the manuscript.
The author is responsible for the submission.
\section{Preliminaries}\label{sec:preliminaries}

We fix the conventions on forms, currents and pluripolar sets, and we state the known theorems that the proofs use.

\subsection{Conventions}\label{subsec:conventions}

\emph{Forms and metrics.}
Let $m\ge1$, and let $z_1,\dots,z_m$ be the coordinates of $\C^m$.
We write
\[
\beta=dd^c\lvert z\rvert^2=i\sum_{j=1}^mdz_j\wedge d\bar z_j
\]
for the standard K\"ahler form of $\C^m$.
We write $\Delta$ for the open unit disc in $\C$.
We write a real $(1,1)$-form $\omega$ on an open subset of $\C^m$, with a Hermitian matrix $M=(M_{jk})$ of functions, as
\begin{equation}\label{eq:matrix}
\omega=i\sum_{j,k=1}^mM_{jk}\,dz_j\wedge d\bar z_k .
\end{equation}
The form is positive if $M$ is positive semidefinite at every point.
For real $(1,1)$-forms $\alpha$ and $\alpha'$, we write $\alpha\le\alpha'$ if $\alpha'-\alpha$ is positive.
In higher bidegree, we use positivity only for products of positive $(1,1)$-forms, such as $\beta^{m-1}$.
A product of positive $(1,1)$-forms is a positive form, and its product with a positive $(1,1)$-current is a positive current \cite[Chapter~III, Proposition~1.11 and Definition~1.13]{Dem}.
In top degree, these products are positive measures.
Let $J$ be the complex structure.
The Riemannian metric of a K\"ahler form is $g_\omega(X,Y)=\omega(X,JY)$.
Since $\beta^m=2^mm!\,dV$, we have
\begin{equation}\label{eq:trace-density}
\omega\wedge\beta^{m-1}=2^m(m-1)!\,\operatorname{tr}M\,dV .
\end{equation}
On a complex affine subspace, we use unitary coordinates, and we write $\beta$ also for the restriction of $\beta$ to the subspace.

\emph{Positive currents.}
The \emph{trace measure} of a positive $(1,1)$-current $T$ on an open subset of $\C^m$ is $T\wedge\beta^{m-1}$.
The coefficients of $T$ are measures whose total variations are bounded by a constant multiple of the trace measure.
In particular, the coefficients of a positive form $\omega$ on an open set $O'$ are locally integrable in a larger open set $O$ if and only if $\int_{K\cap O'}\omega\wedge\beta^{m-1}<\infty$ for every compact $K\subset O$.
In this case, the extension of $\omega$ by zero is a positive current on $O$.

\emph{Differentials of real functions.}
For a real function $a$, we have $da\wedge d^ca=i\partial a\wedge\bar\partial a$, and the matrix of this form has the entries $\tfrac{\partial a}{\partial z_j}\overline{\tfrac{\partial a}{\partial z_k}}$.
Let $\nabla$ be the Euclidean gradient.
The trace of this matrix is $\tfrac14\lvert\nabla a\rvert^2$, so \eqref{eq:trace-density} gives
\begin{equation}\label{eq:gradient-trace}
da\wedge d^ca\wedge\beta^{m-1}=2^{m-2}(m-1)!\,\lvert\nabla a\rvert^2\,dV .
\end{equation}
For functions in the Sobolev space $W^{1,2}_{\mathrm{loc}}$, we use these formulas with the distributional derivatives.
Since $d^ca=-\tfrac12\,da\circ J$, for every real tangent vector $X$ we have
\begin{equation}\label{eq:gradient-levi}
(da\wedge d^ca)(X,JX)=\tfrac12\bigl(da(X)^2+da(JX)^2\bigr) .
\end{equation}
If $a\ge0$ is plurisubharmonic and of class $C^2$, then $dd^c(a^2)=2\,da\wedge d^ca+2a\,dd^ca$ gives
\begin{equation}\label{eq:square}
2\,da\wedge d^ca\le dd^c(a^2) .
\end{equation}

Let $\Theta$ be a product of $m-1$ smooth positive $(1,1)$-forms.
For smooth real functions $a$ and $b$, the product $da\wedge d^cb\wedge\Theta$ is symmetric in $a$ and $b$, and it is nonnegative for $a=b$.
For measurable $\theta\ge0$, the Cauchy--Schwarz inequality therefore gives
\begin{equation}\label{eq:cauchy-schwarz}
\Bigl\lvert\int\theta\,da\wedge d^cb\wedge\Theta\Bigr\rvert^2
\le\int\theta\,da\wedge d^ca\wedge\Theta\int\theta\,db\wedge d^cb\wedge\Theta
\end{equation}
whenever the integrals on the right are finite.

\emph{Pluripolar sets.}
A subset $A$ of $\C^m$ is \emph{pluripolar} if there is a plurisubharmonic function $v\not\equiv-\infty$ on $\C^m$ with $A\subset\{v=-\infty\}$.
We call such a function $v$ a \emph{pole function} for $A$.
For subsets of a complex affine subspace of dimension $m$, both terms refer to the subspace, which we identify with $\C^m$ by an affine unitary map.
By Josefson's theorem (\cite{Jo78}, \cite[Theorem~6.8]{BT82}), this definition is equivalent to the local one of \cite[Definition~6.7]{BT82}.
In the local definition, every point of $A$ has a connected open neighbourhood $O$ and a plurisubharmonic function $v\not\equiv-\infty$ on $O$ with $A\cap O\subset\{v=-\infty\}$.
A subset $A$ of an open set $\Omega$ is \emph{complete pluripolar} in $\Omega$ if every point of $\Omega$ has a connected open neighbourhood $O\subset\Omega$ and a plurisubharmonic function $v\not\equiv-\infty$ on $O$ with $A\cap O=\{v=-\infty\}$.

Pluripolar sets have Lebesgue measure zero, because pole functions are locally integrable.
A countable union of pluripolar sets $A_j$, $j\ge1$, is pluripolar.
Indeed, choose pole functions $v_j$ for $A_j$ with $v_j\le0$ on $\{\lvert z\rvert<j\}$, and a point $x$ with $v_j(x)>-\infty$ for all $j$, which exists because pluripolar sets have measure zero.
If the numbers $\varepsilon_j>0$ are so small that $\sum_j\varepsilon_jv_j(x)$ converges, then $\sum_j\varepsilon_jv_j$ is a pole function for $\bigcup_jA_j$.

\emph{Plurisubharmonic functions and regularization.}
We write $\PSH(O)$ for the set of plurisubharmonic functions on an open set $O\subset\C^m$; a function in $\PSH(O)$ may be identically $-\infty$ on connected components of $O$.
Let $u\in\PSH(O)$ be not identically $-\infty$ on any connected component of $O$.
Then $u$ is locally integrable.
Two plurisubharmonic functions on $O$ that agree almost everywhere are equal, because the value at a point is the limit of the means over the balls that shrink to the point.
Fix a smooth radial probability density $\rho$ with support in the closed unit ball, and put $\rho_j(z)=j^{2m}\rho(jz)$.
The \emph{regularizations} $u*\rho_j$ are smooth and plurisubharmonic on the set of points of $O$ whose distance to the complement of $O$ is greater than $1/j$, and they decrease to $u$ as $j\to\infty$.
If $K\subset O$ is compact and $u<c$ on $K$ for a constant $c$, then $u*\rho_j<c$ in a neighbourhood of $K$ for all large $j$, by compactness and because the sequence decreases.

\subsection{Pluripolar sets and capacity}\label{subsec:pluripolar}

\begin{lemma}[Removable singularities {\cite[Chapter~I, Theorem~5.24]{Dem}}]\label{fact:removable}
Let $O\subset\C^m$ be an open set, $A\subset O$ a relatively closed pluripolar set, and $u$ a plurisubharmonic function on $O\setminus A$.
Suppose that every point of $A$ has a neighbourhood $O'\subset O$ such that $u$ is bounded above on $O'\setminus A$.
Then $u$ extends to a unique plurisubharmonic function on $O$.
\end{lemma}

We also use the capacity of Bedford and Taylor \cite{BT82}.
For a locally bounded plurisubharmonic function $u$ on an open subset of $\C^m$, the measure $(dd^cu)^m$ is defined in the sense of \cite[Section~2]{BT82}.
Let $B\subset\C^m$ be a bounded open ball and $K\subset B$ a compact set.
The \emph{relative capacity} of $K$ is
\[
C(K,B)=\sup\Bigl\{\int_K(dd^cu)^m:\ u\in\PSH(B),\ 0<u<1\Bigr\},
\]
and the \emph{relative extremal function} $h_K$ is the upper semicontinuous regularization of
\[
\sup\{u\in\PSH(B):\ u<0\text{ on }B,\ u\le-1\text{ on }K\}.
\]

\begin{lemma}[Bedford--Taylor]\label{fact:capacity}
Let $B\subset\C^m$ be a bounded open ball and $K\subset B$ a compact set.
\begin{enumerate}
\item\label{it:cap-extremal} The function $h_K$ is plurisubharmonic with $-1\le h_K\le0$, it equals $-1$ in the interior of $K$, and $h_K(z)\to0$ as $z\to\partial B$.
\item\label{it:cap-mass} \textup{(\cite[Proposition~5.3]{BT82})} The measure $(dd^ch_K)^m$ vanishes on $B\setminus K$ and has total mass $C(K,B)$.
\item\label{it:cap-zero} \textup{(\cite[Proposition~6.4~(iii) and Theorem~6.9]{BT82})} The set $K$ is pluripolar if and only if $C(K,B)=0$.
\item\label{it:cap-convergence} \textup{(\cite[Theorem~2.1]{BT82})} Let $u$ and $u_j$, $j\ge1$, be locally bounded plurisubharmonic functions on an open set $O\subset\C^m$ such that $u_j$ decreases to $u$. Then $\int\theta(dd^cu_j)^m\to\int\theta(dd^cu)^m$ for every continuous function $\theta$ with compact support in $O$.
\item\label{it:cap-comparison} \textup{(\cite[Theorem~4.1]{BT82})} Let $u$ and $u'$ be bounded plurisubharmonic functions on $B$ such that the lower limit of $u-u'$ at every point of $\partial B$ is nonnegative. Then
\[
\int_{\{u<u'\}}(dd^cu')^m\le\int_{\{u<u'\}}(dd^cu)^m .
\]
\end{enumerate}
\end{lemma}

Part \ref{it:cap-extremal} follows from the definition: if $B=\{\lvert z-x\rvert<r\}$, then the family in the supremum contains the constant $-1$ and, for large $c$, the function $c(\lvert z-x\rvert^2-r^2)$.

The operator $dd^c$ in \cite[Section~1]{BT82} is $2i\partial\bar\partial$, twice the operator used here.
The measures $(dd^cu)^m$ and the capacity are therefore $2^{-m}$ times those of \cite{BT82}, and the statements of \cref{fact:capacity} are not affected.

\subsection{\texorpdfstring{$L^2$}{L2} extension}\label{subsec:l2}

\begin{lemma}[Ohsawa--Takegoshi {\cite[Theorems~3.4 and~4.2]{Oh20}}]\label{fact:ot}
Let $\Omega\subset\C^n$ be a bounded pseudoconvex domain and $H\subset\C^n$ a complex affine subspace of codimension $k$, $1\le k\le n$.
There is a constant $C\ge1$, depending only on the diameter of $\Omega$ and on $k$, with the following property.
Let $\varphi$ be a plurisubharmonic function on $\Omega$, and let $f$ be a holomorphic function on $\Omega\cap H$ with $\int_{\Omega\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$.
Then there is a holomorphic function $F$ on $\Omega$ with $F=f$ on $\Omega\cap H$ and
\[
\int_\Omega\lvert F\rvert^2e^{-\varphi}\,dV\le C\int_{\Omega\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H .
\]
\end{lemma}

\begin{remark}\label{rem:ot-convention}
In \cref{fact:ot}, the weight $\varphi$ may be identically $-\infty$ on a connected component of $\Omega\cap H$; then $f=0$ on this component, and the integrand is $0$ there by the convention of \cref{sec:introduction}.
This case, and that of a general $\varphi$, follow from the case of weights that are bounded below.
Indeed, apply the lemma to the weights $\varphi_j=\max(\varphi,-j)$, which satisfy $\lvert f\rvert^2e^{-\varphi_j}\le\lvert f\rvert^2e^{-\varphi}$.
Since $\varphi_j\le\varphi_1$, the resulting functions $F_j$ are bounded in $L^2_{\mathrm{loc}}(\Omega)$, and a subsequence converges locally uniformly to a holomorphic function $F$ with $F=f$ on $\Omega\cap H$.
For fixed $l$ and $j\ge l$, we have $e^{-\varphi_l}\le e^{-\varphi_j}$, so Fatou's lemma bounds $\int_\Omega\lvert F\rvert^2e^{-\varphi_l}\,dV$ by $C\int_{\Omega\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H$.
Monotone convergence as $l\to\infty$ gives the estimate for $\varphi$.
\end{remark}
\section{Cutoff functions of a complete metric}\label{sec:cutoffs}

A complete K\"ahler form $\omega$ on $D$ gives cutoff functions with compact support in $D$ whose gradients are small when measured by $\omega$.
On a ball where $\omega$ has finite mass, their Euclidean Dirichlet integrals tend to zero, so an integration by parts on $D$ leaves no contribution from $E=\interior\overline D\setminus D$.
We derive three consequences on such balls.
Holomorphic functions that are locally $L^2$ near $E$ extend across $E$ (\cref{lem:cutoff}).
The set $E$ is pluripolar where $\omega$ extends to a closed positive current (\cref{lem:pluripolar-from-current}).
If $E$ is pluripolar, then a plurisubharmonic function whose positive part has finite Dirichlet integral extends across $E$ (\cref{lem:energy}).

\subsection{Cutoff functions and extension of holomorphic functions}\label{subsec:cutoff-extension}

We state the cutoff lemma for open sets that need not be connected, because we also apply it on complex affine subspaces.

\begin{lemma}\label{lem:cutoff}
Let $X\subset\C^m$, $m\ge1$, be an open set and $\omega$ a K\"ahler form on $X$ that is complete on each connected component of $X$.
\begin{enumerate}
\item\label{it:cutoff-gradient} There are functions $\chi_\nu\in C_c^\infty(X)$, $\nu\ge1$, with $0\le\chi_\nu\le1$ and
\begin{equation}\label{eq:cutoff-gradient}
d\chi_\nu\wedge d^c\chi_\nu\le4^{-\nu}\omega ,
\end{equation}
such that, for every compact set $K\subset X$, we have $\chi_\nu=1$ on $K$ for all large $\nu$.
\item\label{it:cutoff-extension} Let $B\subset\C^m$ be an open ball that meets $X$ with $\int_{B\cap X}\omega\wedge\beta^{m-1}<\infty$. Then $B\setminus X$ has measure zero, and the functions $\chi_\nu$ of \ref{it:cutoff-gradient}, extended by zero to $\C^m$, satisfy $\nabla\chi_\nu\to0$ in $L^2(B)$. Every holomorphic function on $B\cap X$ that is in $L^2(K\cap X)$ for each compact $K\subset B$ extends to a holomorphic function on $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:cutoff-gradient} Let $X_1,X_2,\dots$ be the connected components of $X$.
By \cite[Chapter~VIII, Lemma~2.4]{Dem}, there are functions $\chi_{i,\nu}\in C_c^\infty(X_i)$, $\nu\ge1$, with values in $[0,1]$ and $\lvert d\chi_{i,\nu}\rvert_{g_\omega}\le2^{-\nu}$ such that, on every compact subset of $X_i$, we have $\chi_{i,\nu}=1$ for all large $\nu$.
Put $\chi_\nu=\sum_{i\le\nu}\chi_{i,\nu}$.
The terms have disjoint supports, and a compact subset of $X$ meets only finitely many of the sets $X_i$, so the functions $\chi_\nu$ have the same properties on $X$.
Since $g_\omega(Y,Y)=g_\omega(JY,JY)=\omega(Y,JY)$ for every real tangent vector $Y$, \eqref{eq:gradient-levi} gives $(d\chi_\nu\wedge d^c\chi_\nu)(Y,JY)\le4^{-\nu}\omega(Y,JY)$, which is \eqref{eq:cutoff-gradient}.

\ref{it:cutoff-extension} We multiply \eqref{eq:cutoff-gradient} by $\beta^{m-1}$, integrate over $B\cap X$ and use \eqref{eq:gradient-trace}.
This shows that $\nabla\chi_\nu\to0$ in $L^2(B)$.

To extend a holomorphic function $h$, we let $\nu\to\infty$ in $\bar\partial(\chi_\nu h)=h\,\bar\partial\chi_\nu$; the case $h=1$ then shows that $B\setminus X$ has measure zero.
Let $h$ be a holomorphic function on $B\cap X$ that is in $L^2(K\cap X)$ for each compact $K\subset B$, and extend it by $0$ to $B$.
Then $h\in L^2_{\mathrm{loc}}(B)$, and $\chi_\nu h\to h$ in $L^2_{\mathrm{loc}}(B)$ by dominated convergence.
Since $\chi_\nu$ has compact support in $X$ and $h$ is holomorphic on $B\cap X$, we have $\bar\partial(\chi_\nu h)=h\,\bar\partial\chi_\nu$ on $B$.
By the Cauchy--Schwarz inequality, the right-hand side tends to zero in $L^1_{\mathrm{loc}}(B)$.
Hence $\bar\partial h=0$ in the sense of distributions on $B$, and $h$ agrees almost everywhere with a holomorphic function on $B$.
The two functions agree on the open set $B\cap X$ by continuity.

Finally, take $h=1$ on $B\cap X$.
Its holomorphic extension is equal to $1$ on the nonempty open set $B\cap X$, and hence on $B$ by the identity theorem.
It agrees almost everywhere on $B$ with the extension of $h$ by zero, so $B\setminus X$ has measure zero.
\end{proof}

\begin{remark}\label{rem:restricted-complete}
Let $\omega$ be a complete K\"ahler form on a domain $D\subset\C^n$, and let $H\subset\C^n$ be a complex affine subspace of positive dimension that meets $D$.
Then the restriction of $\omega$ to each connected component $X$ of $D\cap H$ is complete, so \cref{lem:cutoff} applies to $D\cap H$ as an open subset of $H$.
Indeed, $X$ is a closed submanifold of $D$, and the distance of the restricted form on $X$ is not smaller than the distance of $\omega$ on $D$.
\end{remark}

\subsection{Pluripolarity of \texorpdfstring{$\interior\overline D\setminus D$}{the complement of D}}\label{subsec:cutoff-pluripolar}

\begin{lemma}\label{lem:pluripolar-from-current}
Let $D\subset\C^n$ be a bounded domain, $\omega$ a complete K\"ahler form on $D$, $U=\interior\overline D$ and $E=U\setminus D$.
Let $O\subset U$ be an open set and $T$ a closed positive $(1,1)$-current on $O$ with $T=\omega$ on $O\cap D$.
Then $E\cap O$ is pluripolar.
\end{lemma}

\begin{proof}
We show that $(dd^cu)^n$ gives no mass to $E$ for every bounded plurisubharmonic function $u$.
For this, we replace the factors of $\beta^n$ one by one by factors $dd^cu$, using the functions $1-\chi_\nu$ as cutoffs near $E$.

\emph{Reduction.}
Let $B$ be an open ball with $\overline B\subset O$.
It meets $D$ because $D$ is dense in $U$, and $\int_{B\cap D}\omega\wedge\beta^{n-1}\le\int_{\overline B}T\wedge\beta^{n-1}<\infty$.
By \cref{lem:cutoff}~\ref{it:cutoff-extension}, $E\cap B$ has measure zero.
The set $E\cap O$ is the union of countably many compact sets, each contained in a ball $B$ of this kind.
Since countable unions of pluripolar sets are pluripolar (\cref{subsec:conventions}), it suffices to show that every compact set $K\subset E\cap B$ is pluripolar.
By \cref{fact:capacity}~\ref{it:cap-zero}, this follows if $\int_K(dd^cu)^n=0$ for every plurisubharmonic function $u$ on $B$ with $0<u<1$.
We fix $B$, $K$ and $u$.

\emph{Mass near $E$.}
Let $B'$ be an open ball with the same centre as $B$, with $K\subset B'$ and $\overline{B'}\subset B$.
Let $\mathcal V$ be the set of smooth plurisubharmonic functions $v$ on $B'$ with $0\le v\le1$.
Let $\chi_\nu$ be the functions of \cref{lem:cutoff} for $X=D$, extended by zero to $\C^n$, and put $b_\nu=1-\chi_\nu$.
These functions are smooth with values in $[0,1]$, they equal $1$ on $E$, and they converge pointwise on $U$ to the indicator function of $E$.
We shall prove that
\begin{equation}\label{eq:mass-near-defect}
\lim_{\nu\to\infty}\,\sup_{v\in\mathcal V}\int b_\nu\theta\,(dd^cv)^l\wedge\beta^{n-l}=0
\end{equation}
for $0\le l\le n$ and every nonnegative $\theta\in C_c^\infty(B')$.
The limit has to be uniform in $v$, because we apply it to the regularizations $u_j$ of $u$ and let $j\to\infty$ before $\nu\to\infty$.

\emph{Uniform bounds.}
For $v\in\mathcal V$ and $0\le l\le n-1$, put $\Theta=(dd^cv)^l\wedge\beta^{n-1-l}$.
This form is smooth, closed and positive.
For every nonnegative $\theta\in C_c^\infty(B')$ there is a constant $C$, independent of $v$ and $l$, with
\begin{equation}\label{eq:uniform-mass}
\int\theta\,T\wedge\Theta\le C
\quad\text{and}\quad
\int\theta\,dv\wedge d^cv\wedge\Theta\le\tfrac12\int\theta\,dd^c(v^2)\wedge\Theta\le C .
\end{equation}
The middle inequality is \eqref{eq:square}.
The two bounds by $C$ are the Chern--Levine--Nirenberg inequalities \cite[Chapter~III, (3.3)]{Dem}, because $v$ and $v^2$ are plurisubharmonic with values in $[0,1]$.

\emph{Proof of \eqref{eq:mass-near-defect}.}
We use induction on $l$.
For $l=0$, the integral does not depend on $v$.
It tends to $\int_{E\cap B'}\theta\beta^n=0$ by dominated convergence, because $E\cap B$ has measure zero.

Let $0\le l\le n-1$, and suppose that \eqref{eq:mass-near-defect} holds for $l$ and every $\theta$.
Since $\Theta$ is closed and $db_\nu=-d\chi_\nu$, Stokes' theorem gives
\begin{equation}\label{eq:capacity-stokes}
\int b_\nu\theta\,dd^cv\wedge\Theta
=\int\theta\,d\chi_\nu\wedge d^cv\wedge\Theta
-\int b_\nu\,d\theta\wedge d^cv\wedge\Theta .
\end{equation}
By \eqref{eq:cauchy-schwarz}, \eqref{eq:cutoff-gradient} and \eqref{eq:uniform-mass}, the square of the first integral on the right is at most
\[
4^{-\nu}\int_D\theta\,\omega\wedge\Theta\int\theta\,dv\wedge d^cv\wedge\Theta\le4^{-\nu}C^2 ,
\]
because $T$ is positive and equal to $\omega$ on $O\cap D$.

For the last integral in \eqref{eq:capacity-stokes}, choose $\theta_1\in C_c^\infty(B')$ with $0\le\theta_1\le1$ and $\theta_1=1$ on $\operatorname{supp}\theta$, and a constant $c_1$ with $d\theta\wedge d^c\theta\le c_1\beta$.
Let $C'$ be the constant of \eqref{eq:uniform-mass} for $\theta_1$.
By \eqref{eq:cauchy-schwarz} with the weight $b_\nu\theta_1\le\theta_1$, the square of the last integral is at most
\[
c_1C'\int b_\nu\theta_1\,(dd^cv)^l\wedge\beta^{n-l} .
\]
By the induction hypothesis for $\theta_1$, this tends to zero as $\nu\to\infty$, uniformly in $v\in\mathcal V$.
This proves \eqref{eq:mass-near-defect} for $l+1$.

\emph{Conclusion.}
Choose $\theta\in C_c^\infty(B')$ with $0\le\theta\le1$ and $\theta=1$ on $K$.
For all large $j$, the regularizations $u_j$ of $u$ belong to $\mathcal V$, and they decrease to $u$ on $B'$.
By \cref{fact:capacity}~\ref{it:cap-convergence}, for fixed $\nu$ the integrals $\int b_\nu\theta(dd^cu_j)^n$ converge to $\int b_\nu\theta(dd^cu)^n$ as $j\to\infty$.
Hence \eqref{eq:mass-near-defect} with $l=n$ gives $\int b_\nu\theta(dd^cu)^n\to0$ as $\nu\to\infty$.
Since $b_\nu\theta=1$ on $K$, it follows that $\int_K(dd^cu)^n=0$.
\end{proof}

\subsection{Plurisubharmonic functions of finite Dirichlet integral}\label{subsec:cutoff-energy}

\begin{lemma}\label{lem:energy}
The following two statements hold.
\begin{enumerate}
\item\label{it:energy-ineq} Let $a\ge0$ be a locally bounded plurisubharmonic function on an open set $O\subset\C^m$, $m\ge1$. Then $a\in W^{1,2}_{\mathrm{loc}}(O)$, and
\begin{equation}\label{eq:energy-ineq}
2\,da\wedge d^ca\wedge\beta^{m-1}\le dd^c(a^2)\wedge\beta^{m-1}
\end{equation}
as measures on $O$.
\item\label{it:energy-bound} Let $D\subset\C^n$ be a bounded domain, $\omega$ a complete K\"ahler form on $D$, $U=\interior\overline D$ and $E=U\setminus D$. Let $B$ be an open ball with $\overline B\subset U$ and $\int_{B\cap D}\omega\wedge\beta^{n-1}<\infty$. Let $u$ be a plurisubharmonic function on $D$ such that $a=\max(u,0)$ satisfies
\begin{equation}\label{eq:energy-hyp}
\int_{B\cap D}\lvert\nabla a\rvert^2\,dV<\infty .
\end{equation}
Then every point of $E\cap B$ has a neighbourhood $O'\subset B$ such that $u$ is bounded above on $O'\cap D$. If, in addition, $E\cap B$ is pluripolar, then the restriction of $u$ to $B\cap D$ extends to a plurisubharmonic function on $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:energy-ineq} If $a$ is smooth, then \eqref{eq:energy-ineq} follows from \eqref{eq:square}.
In general, let $a_j$ be the regularizations of $a$.
They are locally uniformly bounded and decrease to $a$, so the measures $dd^c(a_j^2)\wedge\beta^{m-1}$ converge weakly to $dd^c(a^2)\wedge\beta^{m-1}$.
By the smooth case and \eqref{eq:gradient-trace}, the gradients $\nabla a_j$ are bounded in $L^2$ on every compact subset of $O$.
Hence $a\in W^{1,2}_{\mathrm{loc}}(O)$, and $\nabla a_j\to\nabla a$ weakly in $L^2_{\mathrm{loc}}(O)$.
The inequality \eqref{eq:energy-ineq} passes to the limit, because for every nonnegative $\xi\in C_c^\infty(O)$ the integral $\int\xi\lvert\nabla a\rvert^2\,dV$ is at most the lower limit of the integrals $\int\xi\lvert\nabla a_j\rvert^2\,dV$.

\ref{it:energy-bound} We show that $a$, extended by zero, agrees almost everywhere on $B$ with a subharmonic function, which is locally bounded above.
The ball $B$ meets $D$ because $D$ is dense in $U$.
Let $\chi_\nu$ be the functions of \cref{lem:cutoff} for $X=D$, extended by zero to $\C^n$.
By \cref{lem:cutoff}~\ref{it:cutoff-extension}, $E\cap B$ has measure zero, and $\nabla\chi_\nu\to0$ in $L^2(B)$.
Since $u$ is upper semicontinuous, $a$ is locally bounded on $D$, and $a\in W^{1,2}_{\mathrm{loc}}(D)$ by \ref{it:energy-ineq}.
We extend $a$ and $\nabla a$ by zero to $E\cap B$.

\emph{Truncations.}
Since $a$ may be unbounded near $E$, the term $a\,\nabla\chi_\nu$ need not tend to zero, and we first consider bounded truncations.
For $t>0$, let $a_t=\min(a,t)$ on $B$.
On $B\cap D$, the chain rule gives $a_t\in W^{1,2}_{\mathrm{loc}}(B\cap D)$ and $\lvert\nabla a_t\rvert\le\lvert\nabla a\rvert$.
We extend $\nabla a_t$ by zero to $E\cap B$ as well.
The function $\chi_\nu a_t$ has support in a compact subset of $D$, and its gradient on $B$ is $\chi_\nu\nabla a_t+a_t\nabla\chi_\nu$.
As $\nu\to\infty$, we have $\chi_\nu a_t\to a_t$ and $\chi_\nu\nabla a_t\to\nabla a_t$ in $L^2(B)$ by dominated convergence and \eqref{eq:energy-hyp}.
Moreover, $\lvert a_t\nabla\chi_\nu\rvert\le t\lvert\nabla\chi_\nu\rvert\to0$ in $L^2(B)$.
Hence $a_t\in W^{1,2}(B)$, and its distributional gradient on $B$ is $\nabla a_t$.

\emph{The function $a$ is in $L^2(B)$.}
Fix an open ball $B_0$ with $\overline{B_0}\subset B\cap D$, on which $a$ is bounded.
By Poincar\'e's inequality, the distance in $L^2(B)$ from $a_t$ to its mean over $B_0$ is at most a constant times $\lVert\nabla a\rVert_{L^2(B)}$, and the constant does not depend on $t$.
Hence $a_t$ is bounded in $L^2(B)$ independently of $t$, and $a\in L^2(B)$ by monotone convergence.
As $t\to\infty$, we have $a_t\to a$ and $\nabla a_t\to\nabla a$ in $L^2(B)$ by dominated convergence.
Hence $a\in W^{1,2}(B)$, and its distributional gradient on $B$ is $\nabla a$.

\emph{Subharmonicity.}
Let $\xi\in C_c^\infty(B)$ be nonnegative.
The function $\chi_\nu\xi$ is nonnegative and belongs to $C_c^\infty(B\cap D)$.
Since $a$ is subharmonic on $B\cap D$, we have $\int\nabla a\cdot\nabla(\chi_\nu\xi)\,dV\le0$, that is,
\[
\int_B\chi_\nu\nabla a\cdot\nabla\xi\,dV+\int_B\xi\,\nabla a\cdot\nabla\chi_\nu\,dV\le0 .
\]
As $\nu\to\infty$, the second integral tends to zero by the Cauchy--Schwarz inequality, and the first tends to $\int_B\nabla a\cdot\nabla\xi\,dV$.
Hence the distributional Laplacian of $a$ on $B$ is nonnegative, and $a$ agrees almost everywhere on $B$ with a subharmonic function $s$.
On $B\cap D$, both $a$ and $s$ are subharmonic, so they are equal there.
Since $s$ is upper semicontinuous on $B$, it is locally bounded above, and $u\le a=s$ on $B\cap D$.
Hence $u$ is bounded above near every point of $E\cap B$.

If $E\cap B$ is pluripolar, then \cref{fact:removable} with $O=B$ and $A=E\cap B$ gives the extension of $u$.
\end{proof}
\section{Localization of pluripolarity on a two-plane}\label{sec:localization}

Let $A$ be a closed subset of an open set in $\C^2$ whose complement has a complete K\"ahler form.
We show that $A$ is pluripolar in the part of a ball $V$ where a plurisubharmonic function $q$ is positive, if $q<0$ on $A\cap\partial V$.
In contrast to \cref{lem:pluripolar-from-current}, we assume no bound for the mass of the K\"ahler form near $A$.
In \cref{sec:ambient}, we apply this to $A=L\setminus D$ for two-planes $L$.

\begin{proposition}\label{prop:localization}
Let $W\subset\C^2$ be an open set and $A\subset W$ a relatively closed subset.
Let $\omega_W$ be a K\"ahler form on $W\setminus A$ that is complete on each connected component of $W\setminus A$.
Let $V$ be a bounded open ball with $\overline V\subset W$, and let $q$ be a smooth plurisubharmonic function on a neighbourhood of $\overline V$ with $q<0$ on $A\cap\partial V$.
Then $A\cap V\cap\{q>0\}$ is pluripolar.
\end{proposition}

Let $\theta$ be a cutoff function.
If a plurisubharmonic function $u$ with values in $[0,1]$ vanishes near $A\cap\operatorname{supp}\theta$, then Stokes' theorem bounds $\int\theta\,\omega_W\wedge dd^cu$ by the mass of $\omega_W$ on $\operatorname{supp}d\theta\cap\operatorname{supp}u$.
This bound is uniform in $u$ if that set stays in a fixed compact subset of $W\setminus A$, although $\omega_W$ may have infinite mass near $A$.
In the proof, $u$ is $1$ plus the relative extremal function of a compact set $K_\nu=R\cup Q_\nu$.
Here $Q_\nu$ is a small neighbourhood of the part $Q$ of $A\cap\overline V$ on which $q$ is not too negative, and $R$ is a fixed set on which $q<0$ and which contains the rest of $A\cap\overline V$.
The cutoff functions of \cref{lem:cutoff} show that the Monge--Amp\`ere mass of the extremal function outside $R$ is at most a constant times $2^{-\nu}$.
The comparison theorem with a function built from $q$ bounds this mass from below by a positive constant, independent of $\nu$, times the capacity of a given compact subset of $A\cap V\cap\{q>0\}$.
This capacity is therefore zero.

\begin{proof}
The set $A\cap V\cap\{q>0\}$ is a countable union of compact sets.
Since countable unions of pluripolar sets are pluripolar (\cref{subsec:conventions}), it suffices to show that every compact subset $K$ of it is pluripolar.
We fix $K$.
Choose open balls $B'$ and $B$ with the same centre as $V$, with $\overline V\subset B'$ and $\overline{B'}\subset B$, such that $q$ is smooth and plurisubharmonic on a neighbourhood of $\overline B$.
We take the capacity in $B$, and we use the regularizations of the extremal functions only near $\overline{B'}$.
We show that $C(K,B)=0$.

\emph{Fixed sets.}
The set $A\cap\partial V$ is compact, so there is $\delta>0$ with $q<-2\delta$ on $A\cap\partial V$.
Hence
\[
Q=A\cap\overline V\cap\{q\ge-2\delta\}
\]
is a compact subset of $V$, and it contains $K$.
Choose $\theta\in C_c^\infty(V)$ with $0\le\theta\le1$ and $\theta=1$ on a neighbourhood of $Q$, and put
\[
R=\overline{B'}\cap\{q\le-\delta\},\qquad
F_1=\operatorname{supp}d\theta\cap\{q\ge-\tfrac32\delta\}
\]
(\cref{fig:localization}).
A point of $A\cap\operatorname{supp}d\theta$ does not lie in $Q$, so $q<-2\delta$ at this point.
Hence $F_1$ is a compact subset of $W\setminus A$.
The set $R$ and the three levels of $q$ have the following purpose.
The set $R$ contains the part of $A$ in $\operatorname{supp}d\theta$.
The functions $u_j$ constructed below vanish near $A\cap\operatorname{supp}\theta$ and near the part of $\operatorname{supp}d\theta$ with $q\le-\tfrac32\delta$.
The terms with derivatives of $\theta$ in Stokes' theorem are therefore supported in $F_1$, where $\omega_W$ is bounded.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \begin{scope}
    \clip (0,0) ellipse [x radius=5.3, y radius=2.5];
    \fill[black!12] (-5.4,-2.6) rectangle (-1.6,2.6);
    \fill[black!12] (1.6,-2.6) rectangle (5.4,2.6);
  \end{scope}
  \begin{scope}
    \clip (-2.25,-2.6) rectangle (2.25,2.6);
    \fill[black!40,even odd rule] (0,0) ellipse [x radius=4.1, y radius=1.8]
       (0,0) ellipse [x radius=3.4, y radius=1.3];
  \end{scope}
  \draw[densely dashed] (0,0) ellipse [x radius=4.1, y radius=1.8];
  \draw[densely dashed] (0,0) ellipse [x radius=3.4, y radius=1.3];
  \draw (0,0) ellipse [x radius=4.7, y radius=2.15];
  \draw[very thin] (0,0) ellipse [x radius=5.3, y radius=2.5];
  \foreach \x/\t in {1/{0},1.6/{-\delta},2.25/{-\frac32\delta},3.05/{-2\delta}} {
    \draw[densely dotted] (\x,-2.7) -- (\x,2.7);
    \draw[densely dotted] (-\x,-2.7) -- (-\x,2.7);
    \node[above] at (\x,2.7) {\footnotesize$\t$};
    \node[above] at (-\x,2.7) {\footnotesize$\t$};
  }
  \node[above] at (0,2.7) {\footnotesize$q>0$};
  \draw[dash dot,rounded corners=3pt] (-3.2,-0.22) rectangle (3.2,0.22);
  \draw[line width=0.9pt] (-6.1,0) -- (6.1,0);
  \draw[line width=2.6pt,line cap=butt] (-3.05,0) -- (3.05,0);
  \node[above] at (5.95,0) {$A$};
  \node[above] at (0,0.2) {$Q$};
  \node[below] at (0,-0.2) {$Q_\nu$};
  \node at (0,-1.55) {$F_1$};
  \node at (0,1.55) {$F_1$};
  \node at (1.92,0.7) {$R$};
  \node at (-1.92,0.7) {$R$};
  \draw[very thin] (4.0,1.13) -- (5.6,1.6);
  \node[right] at (5.55,1.6) {$V$};
  \draw[very thin] (4.45,1.36) -- (5.2,2.2);
  \node[right] at (5.15,2.25) {$B'$};
  \draw[very thin] (3.75,-0.73) -- (5.6,-1.3);
  \node[right] at (5.55,-1.35) {$\operatorname{supp}d\theta$};
\end{tikzpicture}
\caption{The sets in the proof of \cref{prop:localization} (schematic).
The horizontal line stands for $A$, and its thick part is $Q$.
The dotted lines are level sets of $q$.
The light region is $R$, and the dark region $F_1$ is the part of $\operatorname{supp}d\theta$ with $q\ge-\frac32\delta$.
On $A\cap\operatorname{supp}d\theta$ we have $q<-2\delta$, so $F_1$ does not meet $A$.
Only $Q_\nu$ depends on $\nu$, and $K_\nu=R\cup Q_\nu$.}
\label{fig:localization}
\end{figure}

\emph{The set $K_\nu$.}
Let $\chi_\nu$ be the functions of \cref{lem:cutoff} for $X=W\setminus A$ and $\omega_W$.
For all large $\nu$, we have $\chi_\nu=1$ on $F_1$, and we consider only such $\nu$.
Let $b_\nu=1-\chi_\nu$ on $W\setminus A$ and $b_\nu=1$ on $A$.
This function is smooth on $W$ with values in $[0,1]$, it equals $0$ on $F_1$ and $1$ near $A$, and $db_\nu\wedge d^cb_\nu\le4^{-\nu}\omega_W$ on $W\setminus A$.

Since $\theta b_\nu=1$ near $Q$, there is a compact neighbourhood $Q_\nu$ of $Q$ in $V$ with $\theta b_\nu=1$ on $Q_\nu$.
Put $K_\nu=R\cup Q_\nu$.
This is a compact subset of $B$, and its interior contains the compact sets
\begin{equation}\label{eq:interior}
A\cap\operatorname{supp}\theta
\qquad\text{and}\qquad
\operatorname{supp}d\theta\cap\{q\le-\tfrac32\delta\} .
\end{equation}
Indeed, the points of $V$ with $q<-\delta$ lie in the interior of $R$, because $V\subset B'$.
The points of $A\cap\operatorname{supp}\theta$ with $q\ge-\delta$ lie in $Q$, and hence in the interior of $Q_\nu$.

Let $h_{K_\nu}$ be the relative extremal function of $K_\nu$ in $B$, and let $u_j$ be the regularizations of $1+h_{K_\nu}$.
By \cref{fact:capacity}~\ref{it:cap-extremal}, for all large $j$ the functions $u_j$ are smooth and plurisubharmonic near $\overline{B'}$ with $0\le u_j\le1$.
They decrease to $1+h_{K_\nu}$.
The function $1+h_{K_\nu}$ vanishes in the interior of $K_\nu$, and the kernel $\rho_j$ has support in the ball of radius $1/j$.
Hence there is an index $j(\nu)$ such that, for all $j\ge j(\nu)$, the function $u_j$ has these properties and vanishes in a neighbourhood of the two sets in \eqref{eq:interior}.

\emph{Uniform estimates.}
Let $j\ge j(\nu)$.
We show that there are constants $C_1$ and $C_2$, independent of $\nu$ and $j$, with
\begin{equation}\label{eq:loc-mass}
\int_{W\setminus A}\theta\,\omega_W\wedge dd^cu_j\le C_1
\quad\text{and}\quad
\int\theta\,du_j\wedge d^cu_j\wedge dd^cu_j\le C_2 .
\end{equation}
Since $u_j$ vanishes near $A\cap\operatorname{supp}\theta$, the form $(\theta\,d^cu_j-u_j\,d^c\theta)\wedge\omega_W$ has compact support in $W\setminus A$.
Since $\omega_W$ is closed and $d\theta\wedge d^cu_j\wedge\omega_W=du_j\wedge d^c\theta\wedge\omega_W$, Stokes' theorem gives
\[
\int_{W\setminus A}\theta\,\omega_W\wedge dd^cu_j=\int_{W\setminus A}u_j\,dd^c\theta\wedge\omega_W .
\]
The integrand on the right is zero outside $F_1$, because $u_j=0$ on the second set in \eqref{eq:interior}.
Since $0\le u_j\le1$ and $dd^c\theta$ is bounded above by a constant multiple of $\beta$, the right-hand side is at most a constant times $\int_{F_1}\beta\wedge\omega_W$.
This integral is finite because $F_1$ is a compact subset of $W\setminus A$.

For the second bound, we use \eqref{eq:square} for $u_j$.
The functions $u_j$ and $u_j^2$ are plurisubharmonic on $B'$ with values in $[0,1]$.
Hence the Chern--Levine--Nirenberg inequalities \cite[Chapter~III, (3.3)]{Dem} on $B'$ bound $\int\theta\,dd^c(u_j^2)\wedge dd^cu_j$ by a constant that depends only on $\theta$ and $B'$.

\emph{Mass outside $R$.}
The function $\theta b_\nu$, extended by zero to $B$, is smooth with compact support in $V$, and Stokes' theorem gives
\[
\int\theta b_\nu\,(dd^cu_j)^2=-\int\theta\,db_\nu\wedge d^cu_j\wedge dd^cu_j-\int b_\nu\,d\theta\wedge d^cu_j\wedge dd^cu_j .
\]
The last integral is zero, because $b_\nu=0$ on $F_1$ and $u_j$ vanishes near the rest of $\operatorname{supp}d\theta$.
In the first integral on the right, $db_\nu=0$ near $A$.
By \eqref{eq:cauchy-schwarz}, \eqref{eq:loc-mass} and the bound for $db_\nu\wedge d^cb_\nu$, the square of this integral is at most $4^{-\nu}C_1C_2$.
With $C_3=(C_1C_2)^{1/2}$, we obtain
\[
\int\theta b_\nu\,(dd^cu_j)^2\le C_32^{-\nu}\qquad(j\ge j(\nu)).
\]
We now let $j\to\infty$ for fixed $\nu$.
By \cref{fact:capacity}~\ref{it:cap-convergence} on $B'$, the measure $\mu_\nu=(dd^ch_{K_\nu})^2$ satisfies $\int\theta b_\nu\,d\mu_\nu\le C_32^{-\nu}$.
By \cref{fact:capacity}~\ref{it:cap-mass}, $\mu_\nu$ vanishes outside $K_\nu=R\cup Q_\nu$, and $\theta b_\nu=1$ on $Q_\nu$.
Therefore
\begin{equation}\label{eq:mass-outside}
\mu_\nu(B\setminus R)\le C_32^{-\nu} .
\end{equation}

\emph{Comparison.}
We compare $h_{K_\nu}$ with a function $\psi$ that is larger than $h_{K_\nu}$ on $K$ and smaller on $R$, so that only the mass in \eqref{eq:mass-outside} enters.
Let $v$ be a plurisubharmonic function on $B$ with $0<v<1$.
Fix $\lambda>0$ so small that $\lambda(\sup_B\lvert q\rvert+\delta)\le\tfrac12$, and put
\[
\psi=-1+\lambda(q+\delta v).
\]
Then $\psi$ is a bounded plurisubharmonic function on $B$ with $\psi\le-\tfrac12$.
On $R$, we have $q\le-\delta$ and $v<1$, so $\psi<-1\le h_{K_\nu}$.
On $K$, we have $q>0$, so $\psi>-1=h_{K_\nu}$, because $K\subset Q$ lies in the interior of $K_\nu$.
Hence
\begin{equation}\label{eq:inclusions}
K\subset\{h_{K_\nu}<\psi\}\subset B\setminus R .
\end{equation}
Moreover,
\begin{equation}\label{eq:ma-lower-bound}
(dd^c\psi)^2=\lambda^2\bigl(dd^cq+\delta\,dd^cv\bigr)^2\ge\lambda^2\delta^2(dd^cv)^2 .
\end{equation}
Indeed, we expand the square and omit the terms $(dd^cq)^2$ and $2\delta\,dd^cq\wedge dd^cv$, which are positive measures \cite[Corollary~2.2]{BT82}.

Since $h_{K_\nu}\to0$ at $\partial B$ and $\psi\le-\tfrac12$, the comparison theorem in \cref{fact:capacity}~\ref{it:cap-comparison} applies to $h_{K_\nu}$ and $\psi$.
Together with \eqref{eq:inclusions}, \eqref{eq:ma-lower-bound} and \eqref{eq:mass-outside}, it gives
\[
\lambda^2\delta^2\int_K(dd^cv)^2
\le\int_{\{h_{K_\nu}<\psi\}}(dd^c\psi)^2
\le\mu_\nu(\{h_{K_\nu}<\psi\})
\le C_32^{-\nu} .
\]
The numbers $\lambda$, $\delta$ and $C_3$ do not depend on $v$ or $\nu$.
Letting $\nu\to\infty$ and taking the supremum over $v$, we obtain $C(K,B)=0$.
By \cref{fact:capacity}~\ref{it:cap-zero}, $K$ is pluripolar.
\end{proof}
\section{The ambient domain and the contact configuration}\label{sec:ambient}

We define the domain $G$ of \cref{thm:ambient} by the properties that it must have, and we show that a failure of pseudoconvexity of $G$ produces a point of $\interior\overline D\setminus G$ with a separating function.

\subsection{The ambient domain}\label{subsec:ambient-domain}

\begin{definition}\label{def:ambient}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain and $\omega$ a complete K\"ahler form on $D$.
Put $U=\interior\overline D$ and $E=U\setminus D$.
Let $G$ be the union of all open sets $O\subset U$ with the following two properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:def-current} The coefficients of $\omega$ on $O\cap D$ are locally integrable in $O$, and the extension of $\omega$ by zero is a closed current on $O$.
\item\label{it:def-psh} For every $u\in\PSH(D)$, there is a plurisubharmonic function on $O$ that is equal to $u$ on $O\cap D$.
\end{enumerate}
Put $S=U\setminus G$.
\end{definition}

The set $D$ is dense in $U$.

\begin{lemma}\label{lem:ambient-local}
Let $D$, $\omega$, $U$, $E$, $G$ and $S$ be as in \cref{def:ambient}.
\begin{enumerate}
\item\label{it:local-domain} The set $G$ is a bounded domain with $D\subset G\subset U$ and $\overline G=\overline D$. The set $S$ is relatively closed in $U$ and contained in $E$.
\item\label{it:local-pluripolar} The set $G\setminus D=E\cap G=E\setminus S$ is pluripolar.
\item\label{it:local-conditions} The set $O=G$ has properties \ref{it:def-current} and \ref{it:def-psh} of \cref{def:ambient}, and the extension to $G$ of a function in $\PSH(D)$ is unique.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:local-domain}
The set $O=D$ has both properties, so $D\subset G\subset U\subset\overline D$.
Hence $G$ is bounded and $\overline G=\overline D$.
The open set $G$ is connected, because it lies between the connected set $D$ and its closure.
The assertions on $S$ follow from its definition and from $D\subset G$.

\ref{it:local-pluripolar}
The equalities of sets follow from $D\subset G\subset U$.
Local integrability and closedness can be tested on the members of an open cover, by a partition of unity.
Hence property \ref{it:def-current} passes from the sets $O$ in \cref{def:ambient} to their union $G$.
The extension of $\omega$ by zero is thus a closed positive current on $G$, and $E\cap G$ is pluripolar by \cref{lem:pluripolar-from-current}.

\ref{it:local-conditions}
Property \ref{it:def-current} was just proved.
Let $u\in\PSH(D)$, and let $u_1$ and $u_2$ be plurisubharmonic functions on open sets $O_1,O_2\subset G$ that are equal to $u$ on $O_1\cap D$ and $O_2\cap D$.
By \ref{it:local-pluripolar}, $u_1=u_2$ almost everywhere on $O_1\cap O_2$, and hence everywhere (\cref{subsec:conventions}).
The extensions of $u$ to the sets $O$ in \cref{def:ambient} therefore define a function on $G$.
It is plurisubharmonic, because plurisubharmonicity is a local property, and it is the only plurisubharmonic extension of $u$ to $G$.
\end{proof}

\begin{lemma}\label{lem:hol-extension}
Let $D$, $\omega$ and $G$ be as in \cref{def:ambient}.
Every holomorphic function on $D$ extends to a unique holomorphic function on $G$.
\end{lemma}

\begin{proof}
Let $h\in\cO(D)$.
The function $\lvert h\rvert^2$ is plurisubharmonic on $D$, so by \cref{lem:ambient-local}~\ref{it:local-conditions} it extends to a plurisubharmonic function on $G$.
Hence $h$ is locally bounded near the set $E\cap G$, which is closed in $G$ and pluripolar by \cref{lem:ambient-local}~\ref{it:local-pluripolar}.
Therefore $h$ extends to a holomorphic function on $G$ \cite[Chapter~I, Corollary~5.25]{Dem}.
The extension is unique, because $D$ is dense in $G$.
\end{proof}

\subsection{The contact configuration}\label{subsec:contact-configuration}

Suppose that $G$ is not pseudoconvex.
We construct a point $p\in S$, a ball $V$ about $p$ and a smooth function $q$ with $q(p)>0$ and $q<0$ on $S\cap\partial V$ that is strictly plurisubharmonic on the planes of an open set of directions.
The following lemma on functions of this kind is used twice.
Here we apply it to a ball that is not known to lie in $U$, and it shows that $p\in U$.
In \cref{sec:contact} we use it to construct functions with poles.

For a complex subspace $P\subset\C^n$, the symbol $|_P$ after a $(1,1)$-form denotes the restriction of the form to tangent vectors in $P$.
If $n=2$, then the only two-dimensional subspace is $P=\C^2$, and we give $P^\perp=\{0\}$ the unit mass.

\begin{lemma}\label{lem:translated-localization}
Let $D$, $\omega$, $U$ and $G$ be as in \cref{def:ambient}.
Let $B\subset\C^n$ be an open ball, $P\subset\C^n$ a complex two-dimensional subspace and $q$ a smooth real function on a neighbourhood of $\overline B$ such that $q<0$ on $\partial B\setminus G$ and $(dd^cq)_z|_P$ is positive definite for every $z\in\overline B$.
Then, for almost every $y\in P^\perp$, the plane $L=y+P$ has the property that
\begin{equation}\label{eq:translated-localization}
(L\setminus D)\cap B\cap\{q>0\}\quad\text{is pluripolar in }L .
\end{equation}
Moreover, $B\cap\{q>0\}\subset U$.
\end{lemma}

\begin{proof}
On $\partial B$, the function $q$ is negative outside $G$, but it can be positive at points of $G\setminus D$.
We therefore add to $q$ a small multiple of a pole function for $G\setminus D$, and we apply \cref{prop:localization} to the sum on $L$.

The set $G\setminus D$ is pluripolar by \cref{lem:ambient-local}.
Let $v$ be a pole function for it on $\C^n$.
The set $\{v=-\infty\}$ has Lebesgue measure zero, so by Fubini's theorem the function $v_L=v|_L$ is not identically $-\infty$ for almost every $y\in P^\perp$.
If $n=2$, this holds for $L=\C^2$ by the choice of $v$.
We show \eqref{eq:translated-localization} for every plane $L$ with $v_L\not\equiv-\infty$ that meets $B$; if $L$ does not meet $B$, the set in \eqref{eq:translated-localization} is empty.
Subtracting a constant from $v$, we may assume that $v\le-1$ on $\overline B$.
The set $B\cap L$ is a ball in $L$ with boundary $\partial B\cap L$.

Let $j\ge1$ be an integer.
On the compact set $(\partial B\cap L)\setminus D$, we have $q+v_L/j<0$.
Indeed, $q<0$ and $v_L\le-1$ at its points outside $G$, and $v_L=-\infty$ at its points in $G\setminus D$.
The regularizations of $v_L$ are continuous and decrease to $v_L$.
By compactness, one of them, denoted by $v_j$, satisfies $q+v_j/j<0$ on $(\partial B\cap L)\setminus D$.
It is a smooth plurisubharmonic function on $L$ with $v_j\ge v_L$, and $q|_L+v_j/j$ is plurisubharmonic on a neighbourhood of $\overline B\cap L$ in $L$.

We claim that $(L\setminus D)\cap B\cap\{q+v_j/j>0\}$ is pluripolar in $L$.
If $D\cap L=\varnothing$, then $q+v_j/j<0$ on $\partial B\cap L$, and the set is empty by the maximum principle.
Otherwise the restriction of $\omega$ to each connected component of $D\cap L$ is complete (\cref{rem:restricted-complete}), and the claim is \cref{prop:localization} for $W=L$, $A=L\setminus D$, the ball $B\cap L$ and the function $q|_L+v_j/j$.
A point of $(L\setminus D)\cap B$ with $q>0$ and $v_L>-\infty$ lies in the set of the claim for all large $j$, because $v_j\ge v_L$.
Thus the set in \eqref{eq:translated-localization} is contained in the union of $\{v_L=-\infty\}$ and of countably many pluripolar sets, and it is pluripolar (\cref{subsec:conventions}).

Pluripolar sets have measure zero.
By \eqref{eq:translated-localization} and Fubini's theorem, the set $B\cap\{q>0\}\setminus D$ therefore has measure zero in $\C^n$.
Hence $D$ is dense in the open set $B\cap\{q>0\}$, which is thus contained in $\interior\overline D=U$.
\end{proof}

\begin{definition}\label{def:contact}
Let $D$, $\omega$, $U$, $G$ and $S$ be as in \cref{def:ambient}.
A \emph{contact configuration} $(p,V,q,\mathcal P,c)$ consists of
\begin{itemize}
\item a point $p\in S$ and an open ball $V$ with centre $p$ and $\overline V\subset U$,
\item a smooth real function $q$ on a neighbourhood of $\overline V$,
\item a nonempty open set $\mathcal P$ in the Grassmannian of complex two-dimensional subspaces of $\C^n$, and a number $c>0$
\end{itemize}
such that
\begin{equation}\label{eq:contact}
\begin{gathered}
q(p)>0,\qquad q<0\ \text{ on }S\cap\partial V,\\
(dd^cq)_z|_P\ge c\,\beta|_P\quad\text{ for all }z\in\overline V\text{ and }P\in\mathcal P .
\end{gathered}
\end{equation}
\end{definition}

\begin{lemma}\label{lem:contact}
Let $D$, $\omega$ and $G$ be as in \cref{def:ambient}, and suppose that $G$ is not pseudoconvex.
Then there is a contact configuration $(p,V,q,\mathcal P,c)$.
\end{lemma}

For $n=2$, we have $\mathcal P=\{\C^2\}$.

\begin{proof}
We enlarge a disc in $G$ to a tube around it until the tube touches the complement of $G$.
\Cref{lem:translated-localization}, applied to the separating function $q$, shows that the contact takes place in $U$.
The radius of the tube contains a factor $e^{\varepsilon\lvert\tau\rvert^2}$, which makes the function that describes the contact strictly plurisubharmonic along the disc.

\emph{The disc and the polynomial.}
Let $\delta_G$ be the Euclidean distance to $\C^n\setminus G$.
Since $G$ is not pseudoconvex, the continuous function $-\log\delta_G$ is not plurisubharmonic, so it violates the submean inequality on some closed disc in $G$.
Thus there are $z_0\in G$ and $w\in\C^n\setminus\{0\}$ such that the affine map $\ell(\tau)=z_0+\tau w$ satisfies $\ell(\overline\Delta)\subset G$ and
\[
-\log\delta_G(z_0)>\frac1{2\pi}\int_0^{2\pi}-\log\delta_G(\ell(e^{i\vartheta}))\,d\vartheta .
\]
Real trigonometric polynomials are uniformly dense in the continuous real functions on $\partial\Delta$, and each of them is the restriction of the real part of a holomorphic polynomial.
We approximate $-\log\delta_G\circ\ell$ on $\partial\Delta$ uniformly from strictly above, so closely that the mean stays below $-\log\delta_G(z_0)$.
This gives a holomorphic polynomial $g$ with
\begin{equation}\label{eq:disc-boundary}
-\log\delta_G(\ell(\tau))<\operatorname{Re}g(\tau)\quad(\lvert\tau\rvert=1),
\qquad
\operatorname{Re}g(0)<-\log\delta_G(z_0) .
\end{equation}

\emph{The contact point.}
Choose $\varepsilon>0$ with $\varepsilon<-\log\delta_G(z_0)-\operatorname{Re}g(0)$, and put
\[
\eta(\tau)=-\log\delta_G(\ell(\tau))-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2\qquad(\lvert\tau\rvert\le1).
\]
Let $\tau_0$ be a point at which $\eta$ attains its maximum over $\overline\Delta$.
By \eqref{eq:disc-boundary}, $\eta<\varepsilon$ on $\partial\Delta$, and $\eta(0)>\varepsilon$ by the choice of $\varepsilon$.
Hence $\lvert\tau_0\rvert<1$.
Let $p$ be a point of $\C^n\setminus G$ nearest to $\ell(\tau_0)$, and put $w'=p-\ell(\tau_0)$.
Then $\lvert w'\rvert=\delta_G(\ell(\tau_0))>0$.

The inequality $\eta\le\eta(\tau_0)$ says that the open balls with centre $\ell(\tau)$ and radius $e^{-\eta(\tau_0)-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2}$, $\lvert\tau\rvert\le1$, lie in $G$.
Their union is a tube around the disc, and $p$ lies on the boundary of the ball for $\tau=\tau_0$ (\cref{fig:contact}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.3cm,y=1.3cm,line cap=round]
  \fill[black!12] plot[domain=-3:3,samples=40] (\x,{1+0.04*(\x-0.4)^2})
    -- plot[domain=3:-3,samples=40] (\x,{-1-0.04*(\x-0.4)^2}) -- cycle;
  \draw plot[domain=-3:3,samples=40] (\x,{1+0.04*(\x-0.4)^2});
  \draw plot[domain=-3:3,samples=40] (\x,{-1-0.04*(\x-0.4)^2});
  \draw[line width=1.6pt] plot[domain=-1.9:2.8,samples=50] (\x,{1+0.24*(\x-0.4)^2});
  \draw[thick] (-3,0) -- (3,0);
  \fill (-3,0) circle (1.6pt) (3,0) circle (1.6pt);
  \fill (0.4,0) circle (1.6pt) node[below] {$\ell(\tau_0)$};
  \draw[dashed,thick] (0.4,1) circle (0.55);
  \fill (0.4,1) circle (2.4pt);
  \draw[fill=white] (-0.145,1.071) circle (2pt) (0.945,1.071) circle (2pt);
  \node[below] at (0.4,0.93) {$p$};
  \node[above] at (0.4,1.55) {$V$};
  \node[above] at (-1.9,0) {$\ell(\overline\Delta)$};
  \node at (-1.9,-0.6) {tube in $G$};
  \node[right] at (2.85,2.38) {$S$};
\end{tikzpicture}
\caption{The tube and the contact point in the proof of \cref{lem:contact} (schematic).
The shaded tube is the union of the balls with centre $\ell(\tau)$ and radius $e^{-\eta(\tau_0)-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2}$, $\lvert\tau\rvert\le1$.
It lies in $G$ and touches $S$ (thick curve) at $p$.
At this stage of the proof, the thick curve stands for $\C^n\setminus G$; the last step shows that $p\in S$.
The function $q$ is positive at $p$ and negative at the points of $S\cap\partial V$ (white).}
\label{fig:contact}
\end{figure}

\emph{Independence of $w$ and $w'$.}
We show that $p$ does not lie on the complex line that contains the disc, so that this line and $p$ span a two-plane.
Suppose that $w'$ is a complex multiple of $w$.
Then $p=\ell(\tau_1)$ for some $\tau_1\in\C$, and $\lvert\tau_1\rvert>1$ because $\ell(\overline\Delta)\subset G$.
Hence the function
\[
\tau\longmapsto-\log\lvert p-\ell(\tau)\rvert-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2
\]
is smooth and strictly subharmonic near $\overline\Delta$, because $\log\lvert p-\ell(\tau)\rvert=\log\lvert w\rvert+\log\lvert\tau_1-\tau\rvert$ is harmonic there.
Since $p\notin G$, it is at most $\eta(\tau)\le\eta(\tau_0)$ on $\overline\Delta$, with equality at $\tau_0$.
This contradicts the maximum principle.
Therefore $w$ and $w'$ are linearly independent over $\C$.

\emph{A function that describes the contact.}
We extend the inequality $\eta\le\eta(\tau_0)$ from the disc to a neighbourhood of $p$.
For this, we assign to each point $z$ near $p$ a parameter $\mu(z)$ of the disc, and we replace $\delta_G(\ell(\tau))$ by the distance from $z$ to $\ell(\mu(z))$.
This gives a smooth function $\sigma$ that vanishes at $p$ and is nonpositive outside $G$.

Let $P_0$ be the complex span of $w$ and $w'$.
There is a complex affine function $\mu$ on $\C^n$ with $\mu(\ell(\tau)+\zeta w')=\tau$ for all $\tau,\zeta\in\C$.
In particular, $\mu(p)=\tau_0$.
Near $p$ put
\[
\sigma(z)=-\log\lvert z-\ell(\mu(z))\rvert-\operatorname{Re}g(\mu(z))+\varepsilon\lvert\mu(z)\rvert^2-\eta(\tau_0) .
\]
This function is smooth near $p$, because $p-\ell(\mu(p))=w'\ne0$, and $\sigma(p)=0$.
If $z\notin G$ is close to $p$, then $\lvert\mu(z)\rvert<1$, and $\lvert z-\ell(\mu(z))\rvert\ge\delta_G(\ell(\mu(z)))$.
Hence
\begin{equation}\label{eq:sigma-on-S}
\sigma(z)\le\eta(\mu(z))-\eta(\tau_0)\le0\qquad\text{for }z\notin G\text{ near }p .
\end{equation}

We compute the Levi form on $P_0$ at $p$.
The map $(\tau,\zeta)\mapsto\ell(\tau)+\zeta w'$ gives coordinates on $p+P_0$, in which $p$ is the point $(\tau_0,1)$ and
\[
\sigma=-\log\lvert\zeta\rvert-\log\lvert w'\rvert-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2-\eta(\tau_0) .
\]
The functions $\log\lvert\zeta\rvert$ and $\operatorname{Re}g(\tau)$ are pluriharmonic near $p$, so $dd^c\sigma|_{P_0}=\varepsilon\,i\,d\tau\wedge d\bar\tau$ there.
This form is degenerate, and we add $\sigma^2$ to $\sigma$ to remove the degeneracy.
Since $\sigma(p)=0$, we have
\[
dd^c(\sigma+\sigma^2)|_{P_0}=\varepsilon\,i\,d\tau\wedge d\bar\tau+2i\,\partial\sigma\wedge\bar\partial\sigma|_{P_0}\qquad\text{at }p .
\]
This form is positive definite.
Indeed, both terms are positive semidefinite, and a vector on which both vanish satisfies $d\tau=0$ and $\partial\sigma=0$.
The coefficient of $d\zeta$ in $\partial\sigma$ is $-\frac12$ at $p$, so also $d\zeta=0$, and the vector is zero.

\emph{The ball $V$ and the function $q$.}
The function $\sigma+\sigma^2$ vanishes at $p$ and is nonpositive outside $G$ near $p$, but it can vanish at other points outside $G$.
We subtract a small multiple of $\lvert z-p\rvert^2$ to make it negative on $\partial V\setminus G$, and then we add a constant that makes it positive at $p$.

The coefficients of $dd^c(\sigma+\sigma^2)$ are continuous near $p$, and the unit sphere of $P_0$ is compact.
Hence there are a number $c>0$, an open neighbourhood $\mathcal P$ of $P_0$ in the Grassmannian and a radius $r>0$ such that, for $V=\{\lvert z-p\rvert<r\}$,
\[
dd^c(\sigma+\sigma^2)_z|_P\ge2c\,\beta|_P\qquad(z\in\overline V,\ P\in\mathcal P).
\]
Choose $r$ small enough that $\sigma$ is smooth with $\lvert\sigma\rvert\le1$ near $\overline V$ and \eqref{eq:sigma-on-S} holds throughout $\overline V\setminus G$.
Put
\[
q(z)=\sigma(z)+\sigma(z)^2-c\,\lvert z-p\rvert^2+\tfrac12cr^2 .
\]
Since $dd^c\lvert z-p\rvert^2=\beta$, we have $(dd^cq)_z|_P\ge c\,\beta|_P$ for $z\in\overline V$ and $P\in\mathcal P$.
Moreover, $q(p)=\frac12cr^2>0$.
On $\partial V\setminus G$ we have $-1\le\sigma\le0$, so $q\le-\frac12cr^2<0$.

\emph{The contact takes place in $U$.}
So far we have used only that $p\notin G$.
The function $q$ is smooth near $\overline V$ with $q(p)>0$ and $q<0$ on $\partial V\setminus G$, and $(dd^cq)|_{P_0}$ is positive definite on $\overline V$.
By \cref{lem:translated-localization} for $B=V$ and $P=P_0$, we have $p\in V\cap\{q>0\}\subset U$, and hence $p\in S$.
The properties of $r$ used above hold for every smaller radius.
We decrease $r$ so that $\overline V\subset U$ and define $q$ with the new radius.
Then \eqref{eq:contact} holds, because $S\cap\partial V\subset\partial V\setminus G$.
\end{proof}
\section{Estimates at a contact point}\label{sec:contact}

We show that a neighbourhood of a contact point has properties \ref{it:def-current} and \ref{it:def-psh} of \cref{def:ambient}.
This contradicts the maximality of $G$ and proves \cref{thm:ambient}.
For a set $X\subset\C^n$ and a complex affine two-plane $L$, we write $X_L=X\cap L$, and $dV_L$ is the Lebesgue measure of $L$.
The restriction of a form to $L$ is its pullback, and differentials of functions on $L$ are taken in $L$.

\subsection{Estimates on two-planes}\label{subsec:planes}

We use Stokes' theorem in the following form.
Let $W$ be an open subset of a complex affine two-plane, and let $T$ be a closed positive $(1,1)$-current on $W$.
Let $\theta$ and $w$ be real functions of class $C^2$ on $W$ such that $\operatorname{supp}\theta\cap\operatorname{supp}w$ is compact.
Then
\begin{equation}\label{eq:plane-stokes}
\int_W\theta\,dd^cw\wedge T=\int_Ww\,dd^c\theta\wedge T .
\end{equation}
Indeed, $d\theta\wedge d^cw$ and $dw\wedge d^c\theta$ have the same $(1,1)$-part, so $\theta\,dd^cw-w\,dd^c\theta$ is the $(1,1)$-part of $d\eta$ with $\eta=\theta\,d^cw-w\,d^c\theta$.
The form $\eta$ is of class $C^1$ with compact support.
The coefficients of $T$ are measures, so $\int_Wd\eta\wedge T=0$ follows from the case of smooth $\eta$ by convolution.

\Cref{lem:plane-estimates} makes \eqref{eq:method-stokes} precise on the planes $L=y+P$.
The test functions must vanish near $E_L$, and for this we use a function with poles on a part of $E_L$.
The lower bound for $dd^cw$ then holds only in the limit and outside a pluripolar set, which the measure $T\wedge\beta|_L$ may charge.
Part~\ref{it:plane-mass} therefore bounds only an absolutely continuous measure $b_L\,dV_L\le T\wedge\beta|_L$.

\begin{lemma}\label{lem:plane-estimates}
Let $D$, $\omega$, $E$ and $G$ be as in \cref{def:ambient}, and let $(p,V,q,\mathcal P,c)$ be a contact configuration (\cref{def:contact}).
Then there are an open ball $N$ with centre $p$ and $\overline N\subset V$, a compact set $F_0\subset G$ and a constant $C_0$ such that, for every $P\in\mathcal P$ and almost every $y\in P^\perp$, the plane $L=y+P$ has the following two properties.
\begin{enumerate}
\item\label{it:plane-mass} Let $T$ be a closed positive $(1,1)$-current on $D_L$, and let $b_L$ be a nonnegative measurable function on $D_L$ with $b_L\,dV_L\le T\wedge\beta|_L$. Then
\begin{equation}\label{eq:plane-estimate}
\int_{N\cap D_L}b_L\,dV_L\le C_0\int_{F_0\cap D_L}T\wedge\beta|_L .
\end{equation}
\item\label{it:plane-closed} Let $T$ be a smooth closed positive $(1,1)$-form on $N\cap D_L$ with $\int_{N\cap D_L}T\wedge\beta|_L<\infty$. Then the extension of $T$ by zero is a closed current on $N_L$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first choose a cutoff function $\theta$ and the sets $N$ and $F_0$ for all planes at once.
On almost every plane $L$, the part of $E_L$ in $V\cap\{q>0\}$ is pluripolar by \cref{lem:translated-localization}.
Hence there are smooth plurisubharmonic functions $v_j$ on $L$ that take large negative values near $E_L\cap\operatorname{supp}\theta\cap\{q\ge\delta\}$, where $\delta=\tfrac13q(p)$, while $v_j/j\to0$ almost everywhere on $V\cap L$.
With $\gamma(s)=\max(s,0)^3$, we prove \ref{it:plane-mass} with the test functions $\gamma(q-\delta+v_j/j)$ and \ref{it:plane-closed} with the cutoff functions $\gamma(1+v_j/j)$.

\emph{Choice of $N$ and $F_0$.}
Put $\delta=\tfrac13q(p)>0$.
The test functions in the proof of \ref{it:plane-mass} will vanish where $q\le\delta$, and near $p$ we use that $q\ge2\delta$.
The set $S$ is relatively closed in $U$ and $\overline V\subset U$, so $S\cap\overline V\cap\{q\ge\delta\}$ is compact.
It does not meet $\partial V$, because $q<0$ on $S\cap\partial V$.
Hence there is a function $\theta\in C_c^\infty(V)$ with $0\le\theta\le1$ that is equal to $1$ on a neighbourhood of $S\cap\overline V\cap\{q\ge\delta\}$.
The set
\[
F_0=\operatorname{supp}d\theta\cap\{q\ge\delta\}
\]
is a compact subset of $V$ that does not meet $S$, so $F_0\subset G$.
Since $p\in S$ and $q(p)=3\delta$, there is an open ball $N$ with centre $p$ such that $\overline N\subset V$, and $\theta=1$ and $q\ge2\delta$ on $\overline N$.
\Cref{fig:method} shows these sets, with $\{q>\delta\}$ in place of $\{w>0\}$.

\emph{Choice of the planes.}
Fix $P\in\mathcal P$.
Since $\overline V\subset U$, we have $\partial V\setminus G=S\cap\partial V$ and $V\setminus D=E\cap V$.
By \eqref{eq:contact}, \cref{lem:translated-localization} applies to $B=V$, $P$ and $q$.
Hence, for almost every $y\in P^\perp$, the plane $L=y+P$ has the property that
\begin{equation}\label{eq:plane-positive-part}
E_L\cap V\cap\{q>0\}\quad\text{is pluripolar in }L .
\end{equation}
We show \ref{it:plane-mass} and \ref{it:plane-closed} for every such plane.
If $V\cap L$ or $D_L$ is empty, then $N\cap D_L=\varnothing$ and there is nothing to prove.
Let both be nonempty.
Then $V\cap L$ is a ball in $L$ with closure $\overline V\cap L\subset U$.

\emph{Functions with poles.}
By \eqref{eq:plane-positive-part}, there is a pole function $v$ on $L$ for $E_L\cap V\cap\{q>0\}$, and after subtracting a constant we have $v<0$ on $\overline V\cap L$.
Put $C_q=\sup_{\overline V}\lvert q\rvert$.
The set $E_L\cap\operatorname{supp}\theta\cap\{q\ge\delta\}$ is compact and contained in $\{v=-\infty\}$.
The regularizations of $v$ (\cref{subsec:conventions}) are smooth and plurisubharmonic on $L$ and decrease to $v$.
After passing to a subsequence, we obtain functions $v_j\ge v$, $j\ge1$, that converge pointwise to $v$ and satisfy $v_j<0$ on $\overline V\cap L$ and
\begin{equation}\label{eq:plane-poles}
v_j<-j(1+C_q)\quad\text{on a neighbourhood of }E_L\cap\operatorname{supp}\theta\cap\{q\ge\delta\}.
\end{equation}
On $V\cap L$, we have $v\le v_j<0$, so $v_j/j\to0$ at every point with $v>-\infty$, that is, almost everywhere for $dV_L$.
Put $\gamma(s)=\max(s,0)^3$ for $s\in\R$.
This function is convex, nondecreasing and of class $C^2$, and $\gamma'(s)=3\max(s,0)^2$.

\emph{Proof of \ref{it:plane-mass}.}
Put $s_j=q-\delta+v_j/j$ and $w_j=\gamma(s_j)$ on a neighbourhood of $\overline V\cap L$.
On $V\cap L$, we have $s_j\le q\le C_q$, and hence $0\le w_j\le C_q^3$.
Moreover,
\begin{equation}\label{eq:plane-test-levi}
dd^cw_j=\gamma'(s_j)\,dd^cs_j+\gamma''(s_j)\,ds_j\wedge d^cs_j\ge c\,\gamma'(s_j)\,\beta|_L
\quad\text{on }V\cap L,
\end{equation}
because $\gamma''\ge0$ and $dd^cs_j\ge dd^c(q|_L)\ge c\,\beta|_L$.
The function $w_j$ vanishes on a neighbourhood of $E_L\cap\operatorname{supp}\theta$.
Indeed, near a point of this set with $q\ge\delta$ we have $s_j<q-\delta-(1+C_q)<0$ by \eqref{eq:plane-poles}, and near a point with $q<\delta$ we have $s_j\le q-\delta<0$.

Hence $\operatorname{supp}\theta\cap\operatorname{supp}w_j\cap L$ is a compact subset of $V\cap D_L$, and \eqref{eq:plane-stokes} on $W=V\cap D_L$ gives
\begin{equation}\label{eq:plane-testing}
\int_{V\cap D_L}\theta\,dd^cw_j\wedge T=\int_{V\cap D_L}w_j\,dd^c\theta\wedge T .
\end{equation}
Let $C_\theta>0$ be a constant with $dd^c\theta\le C_\theta\beta$ on $\C^n$.
The function $w_j$ vanishes where $q\le\delta$, because $s_j\le0$ there.
Hence the integrand on the right of \eqref{eq:plane-testing} vanishes outside $F_0$, and the right side is at most $C_q^3C_\theta\int_{F_0\cap D_L}T\wedge\beta|_L$.

On the left of \eqref{eq:plane-testing}, the integrand is a positive measure by \eqref{eq:plane-test-levi}.
On $N\cap D_L$, we have $\theta=1$, so this measure is at least $c\,\gamma'(s_j)\,T\wedge\beta|_L\ge c\,\gamma'(s_j)\,b_L\,dV_L$.
Consequently,
\[
c\int_{N\cap D_L}\gamma'(s_j)\,b_L\,dV_L\le C_q^3C_\theta\int_{F_0\cap D_L}T\wedge\beta|_L\qquad(j\ge1).
\]
Almost everywhere on $N_L$, we have $s_j\to q-\delta\ge\delta$, so the limit of $\gamma'(s_j)$ is at least $3\delta^2$.
Fatou's lemma gives \eqref{eq:plane-estimate} with $C_0=C_q^3C_\theta/(3c\delta^2)$.
All data that define this constant were chosen before $P$ and $y$.

\emph{Proof of \ref{it:plane-closed}.}
The set $E_L\cap N$ is only known to be pluripolar.
El Mir's extension theorem \cite[Th\'eor\`eme~II.1]{ElM84} assumes a closed complete pluripolar set, and by his example after \cite[Th\'eor\`eme~II.5]{ElM84} it fails for closed pluripolar sets in general.
We use instead that the measure $T\wedge\beta|_L$ is absolutely continuous, and we construct cutoff functions from the functions $v_j$.

On $\overline N$, we have $\theta=1$ and $q\ge2\delta$, so \eqref{eq:plane-poles} gives $v_j<-j$ near $E_L\cap\overline N$.
Put $\zeta_j=\gamma(1+v_j/j)$.
These functions are plurisubharmonic of class $C^2$ with values in $[0,1]$ on $N_L$, they vanish near $E_L\cap\overline N$, and $\zeta_j\to1$ almost everywhere on $N_L$.

It suffices to show that $\int_{N\cap D_L}d\alpha\wedge T=0$ for every smooth real one-form $\alpha$ with compact support in $N_L$.
The forms $d^c\ell$ of real linear functions $\ell$ on $L$ span the constant real one-forms, so we may assume that $\alpha=\xi\,d^c\ell$ with $\xi\in C_c^\infty(N_L)$.
Put $\lambda_j=1-(1-\zeta_j)^2$.
The form $\lambda_j\alpha$ has compact support in $N\cap D_L$, and $d\lambda_j=2(1-\zeta_j)\,d\zeta_j$.
The factor $1-\zeta_j$ in $d\lambda_j$ will make the second integral in the next estimate tend to zero.
Since $T$ is closed, Stokes' theorem gives
\begin{equation}\label{eq:plane-closed-approx}
\int_{N\cap D_L}\lambda_j\,d\alpha\wedge T
=-2\int_{N\cap D_L}(1-\zeta_j)\xi\,d\zeta_j\wedge d^c\ell\wedge T .
\end{equation}
By the Cauchy--Schwarz inequality for the semidefinite form $(a,b)\mapsto da\wedge d^cb\wedge T$ at each point and then for the integral, the square of the right side is at most
\[
4\int_{N\cap D_L}\xi^2\,d\zeta_j\wedge d^c\zeta_j\wedge T
\int_{N\cap D_L}(1-\zeta_j)^2\,d\ell\wedge d^c\ell\wedge T .
\]
We have $2\,d\zeta_j\wedge d^c\zeta_j\le dd^c(\zeta_j^2)$ by \eqref{eq:square}.
By \eqref{eq:plane-stokes} on $W=N\cap D_L$, the first integral is therefore at most
\[
\tfrac12\int_{N\cap D_L}\zeta_j^2\,dd^c(\xi^2)\wedge T\le C_\xi\int_{N\cap D_L}T\wedge\beta|_L
\]
with a constant $C_\xi$ that depends only on $\xi$.
The second integral tends to zero by dominated convergence, because $T\wedge\beta|_L$ is finite and absolutely continuous and $\zeta_j\to1$ almost everywhere.
For the same reason, the left side of \eqref{eq:plane-closed-approx} tends to $\int_{N\cap D_L}d\alpha\wedge T$, which is therefore zero.
\end{proof}

\subsection{Extension of the metric and of plurisubharmonic functions at a contact point}\label{subsec:metric-weights}

We integrate the statements of \cref{lem:plane-estimates} over the planes of finitely many directions.
For $P\in\mathcal P$, let $\sigma_P$ be the pullback to $\C^n$ of the volume form of $P^\perp$ under the orthogonal projection, with $\sigma_P=1$ if $n=2$.
It is a constant positive form of bidegree $(n-2,n-2)$.
Let $X\subset\C^n$ be a Borel set, and let $\mu$ be a form of degree four on $X$ with measurable coefficients.
In unitary coordinates adapted to $P$ and $P^\perp$, Fubini's theorem gives
\begin{equation}\label{eq:slicing}
\int_X\mu\wedge\sigma_P=\int_{P^\perp}\Bigl(\int_{X\cap(y+P)}\mu\Bigr)\,dV_{P^\perp}(y)
\end{equation}
if the coefficients of $\mu$ are integrable or if $\mu$ is nonnegative on all planes $y+P$.

Finitely many directions suffice to bound the trace measure of a positive $(1,1)$-form.
There are a finite set $\mathcal P'\subset\mathcal P$ and $\kappa>0$ such that every positive $(1,1)$-form $\mu$ satisfies
\begin{equation}\label{eq:finite-directions}
\sum_{P\in\mathcal P'}\mu\wedge\beta\wedge\sigma_P\ge\kappa\,\mu\wedge\beta^{n-1} .
\end{equation}
Indeed, the vectors that lie in some plane of the nonempty open set $\mathcal P$ contain a nonempty open subset of $\C^n$, so there is a finite set $\mathcal P'\subset\mathcal P$ whose members together span $\C^n$.
Let $a$ be a constant $(1,0)$-form.
By \eqref{eq:trace-density} on $P$, the form $ia\wedge\bar a\wedge\beta\wedge\sigma_P$ is $4\lvert a|_P\rvert^2\,dV$.
If $a\ne0$, then $a|_P\ne0$ for some $P\in\mathcal P'$, so the left side of \eqref{eq:finite-directions} is positive for $\mu=ia\wedge\bar a$.
By compactness of the unit sphere, \eqref{eq:finite-directions} holds for these $\mu$ with some $\kappa>0$.
At each point, every positive $(1,1)$-form is a sum of such forms.

\begin{lemma}\label{lem:metric-contact}
Let $D$, $\omega$, $E$ and $G$ be as in \cref{lem:plane-estimates}, and let $N$ be the ball of that lemma for a contact configuration.
Then the coefficients of $\omega$ are integrable on $N\cap D$, and the extension $\widetilde\omega$ of $\omega$ by zero is a closed positive current on $N$.
In particular, $E\cap N$ is pluripolar.
\end{lemma}

\begin{proof}
\emph{Mass.}
Let $P\in\mathcal P$.
For almost every $y\in P^\perp$, \cref{lem:plane-estimates}~\ref{it:plane-mass} applies to $L=y+P$, $T=\omega|_{D_L}$ and $b_L\,dV_L=T\wedge\beta|_L$.
We integrate \eqref{eq:plane-estimate} over $y$ and obtain, by \eqref{eq:slicing},
\begin{equation}\label{eq:metric-mass}
\int_{N\cap D}\omega\wedge\beta\wedge\sigma_P\le C_0\int_{F_0\cap D}\omega\wedge\beta\wedge\sigma_P<\infty .
\end{equation}
The right side is finite because $F_0$ is a compact subset of $G$ and the coefficients of $\omega$ are locally integrable in $G$ by \cref{lem:ambient-local}.
The sum of \eqref{eq:metric-mass} over the directions $P\in\mathcal P'$ of \eqref{eq:finite-directions} shows that $\int_{N\cap D}\omega\wedge\beta^{n-1}<\infty$.
Hence the coefficients of $\omega$ are integrable on $N\cap D$, and $\widetilde\omega$ is a positive current on $N$ (\cref{subsec:conventions}).

\emph{Closedness.}
Let $P\in\mathcal P$, and let $\alpha$ be a smooth one-form with compact support in $N$.
By \eqref{eq:metric-mass} and \eqref{eq:slicing}, the trace measure of $\omega|_{D_L}$ is finite on $N\cap D_L$ for almost every $y\in P^\perp$.
By \cref{lem:plane-estimates}~\ref{it:plane-closed}, the integral of $d\alpha\wedge\widetilde\omega$ over $N_L$ is then zero.
Hence \eqref{eq:slicing} gives
\begin{equation}\label{eq:sliced-closedness}
\int_Nd\alpha\wedge\widetilde\omega\wedge\sigma_P=0\qquad(P\in\mathcal P).
\end{equation}

We show that \eqref{eq:sliced-closedness} holds with every constant $(n-2,n-2)$-form in place of $\sigma_P$.
For $n=2$ there is nothing to show, because $\sigma_P=1$.
Let $n\ge3$.
For constant $(1,0)$-forms $a_1,\dots,a_{n-2}$, the number
\[
\int_Nd\alpha\wedge\widetilde\omega\wedge ia_1\wedge\bar a_1\wedge\dots\wedge ia_{n-2}\wedge\bar a_{n-2}
\]
is a polynomial in the real and imaginary parts of the coefficients of the $a_j$.
If the $a_j$ are linearly independent with common kernel $P$, then the product is a positive multiple of $\sigma_P$.
Hence the polynomial vanishes on the nonempty open set of independent tuples whose common kernel lies in $\mathcal P$, and so it vanishes identically.
These products span the space of constant $(n-2,n-2)$-forms \cite[Chapter~III, Lemma~1.4]{Dem}.

Let $\eta$ be a smooth form of degree $2n-3$ with compact support in $N$.
Only its parts of bidegree $(n-1,n-2)$ and $(n-2,n-1)$ contribute to $\int_Nd\eta\wedge\widetilde\omega$.
Each of them is a finite sum of products $\alpha\wedge\sigma$ of a smooth one-form $\alpha$ with compact support in $N$ and a constant $(n-2,n-2)$-form $\sigma$.
Since $d(\alpha\wedge\sigma)=d\alpha\wedge\sigma$, the integral is zero.
Therefore $\widetilde\omega$ is closed on $N$, and $E\cap N$ is pluripolar by \cref{lem:pluripolar-from-current} with $O=N$.
\end{proof}

\begin{lemma}\label{lem:weights-contact}
Let $D$, $\omega$, $G$ and $N$ be as in \cref{lem:metric-contact}.
Then for every plurisubharmonic function $u$ on $D$ the restriction of $u$ to $N\cap D$ extends to a plurisubharmonic function on $N$.
\end{lemma}

\begin{proof}
We bound the Dirichlet integral of $\max(u,0)$ on $N\cap D$ and apply \cref{lem:energy}.
By \cref{lem:ambient-local}, $u$ extends to a plurisubharmonic function $\widehat u$ on $G$.
Put $a=\max(u,0)$ on $D$ and $\widehat a=\max(\widehat u,0)$ on $G$.
These functions are nonnegative, locally bounded and plurisubharmonic, and so are their squares, because $s\mapsto\max(s,0)^2$ is convex and nondecreasing.

\emph{Estimate on a plane.}
Let $P\in\mathcal P$, and let $L=y+P$ be a plane for which the conclusions of \cref{lem:plane-estimates} hold.
Put $a_L=a|_{D_L}$.
By \eqref{eq:energy-ineq}, \cref{lem:plane-estimates}~\ref{it:plane-mass} applies to $T=dd^c(a_L^2)$ and $b_L\,dV_L=2\,da_L\wedge d^ca_L\wedge\beta|_L$.
Choose $\xi\in C_c^\infty(G)$ with $\xi\ge0$ and $\xi=1$ on $F_0$.
The current $dd^c((\widehat a|_{G_L})^2)$ is positive on $G_L$ and equal to $T$ on $D_L$.
Hence
\begin{equation}\label{eq:weight-bound}
\int_{F_0\cap D_L}T\wedge\beta|_L
\le\int_{G_L}\xi\,dd^c\bigl((\widehat a|_{G_L})^2\bigr)\wedge\beta|_L
=\int_{G_L}\widehat a^2\,dd^c(\xi|_L)\wedge\beta|_L
\le C_u
\end{equation}
with a constant $C_u$ that does not depend on $P$ and $y$.
Indeed, $\widehat a$ and the second derivatives of $\xi$ are bounded on $\operatorname{supp}\xi$, and the volumes of the sets $L\cap\operatorname{supp}\xi$ are uniformly bounded.
By \eqref{eq:plane-estimate} and \eqref{eq:weight-bound},
\begin{equation}\label{eq:weight-plane}
\int_{N\cap D_L}da_L\wedge d^ca_L\wedge\beta|_L\le\tfrac12C_0C_u .
\end{equation}

\emph{Integration over the planes.}
By \cref{lem:energy}, $a\in W^{1,2}_{\mathrm{loc}}(D)$.
Fix $P\in\mathcal P$.
For almost every $y\in P^\perp$, the weak differential of $a_L$ is the restriction of $da$ to $D_L$.
To see this, choose smooth functions $a_i$ on $D$ with $\sum_i\lVert a_i-a\rVert_{W^{1,2}(K)}^2<\infty$ for every compact $K\subset D$.
By Fubini's theorem, for almost every $y$ the restrictions of $a_i$ and $da_i$ to $D_L$ converge in $L^2_{\mathrm{loc}}(D_L)$ to those of $a$ and $da$.

We integrate \eqref{eq:weight-plane} over the bounded set of all $y$ for which $L$ meets $N$.
By \eqref{eq:slicing}, $\int_{N\cap D}da\wedge d^ca\wedge\beta\wedge\sigma_P<\infty$ for every $P\in\mathcal P$.
Now \eqref{eq:finite-directions} with $\mu=da\wedge d^ca$ and \eqref{eq:gradient-trace} give $\int_{N\cap D}\lvert\nabla a\rvert^2\,dV<\infty$, which is \eqref{eq:energy-hyp} for the ball $N$.
By \cref{lem:metric-contact}, $\omega$ has finite trace mass on $N\cap D$ and $E\cap N$ is pluripolar.
Hence \cref{lem:energy} gives the extension of $u$ to $N$.
\end{proof}

\subsection{\texorpdfstring{Proofs of \cref{thm:ambient} and \cref{cor:envelope}}{Proofs of Theorem \ref{thm:ambient} and Corollary \ref{cor:envelope}}}\label{subsec:proof-ambient}

\begin{proof}[Proof of \cref{thm:ambient}]
By \cref{lem:ambient-local}, $G$ is a bounded domain with $D\subset G\subset U=\interior\overline D$.

\emph{Pseudoconvexity.}
Suppose that $G$ is not pseudoconvex.
Then \cref{lem:contact} gives a contact configuration with a contact point $p\in S$, and \cref{lem:plane-estimates} gives an open ball $N\subset U$ with centre $p$.
By \cref{lem:metric-contact,lem:weights-contact}, $N$ has both properties of \cref{def:ambient}.
Hence $N\subset G$ by the definition of $G$, and in particular $p\in G$.
This contradicts $p\in S=U\setminus G$.

\emph{Parts \ref{it:amb-pluripolar} and \ref{it:amb-psh}.}
By \cref{lem:ambient-local}, the set $G\setminus D=E\cap G$ is pluripolar and $G$ has both properties of \cref{def:ambient}.
Property \ref{it:def-psh} is part \ref{it:amb-psh}.

\emph{Part \ref{it:amb-current}.}
Property \ref{it:def-current} and the positivity of the extension by zero (\cref{subsec:conventions}) give the first assertion.
Let $B\subset G$ be an open ball.
The local potentials of closed positive $(1,1)$-currents in \cite[Chapter~III, Proposition~1.19]{Dem} are constructed by solving two equations, and both can be solved on all of $B$.
First, by the Poincar\'e lemma for currents \cite[Chapter~I, Theorem~2.24]{Dem}, there is a real current $\eta$ of degree one on $B$ with $\widetilde\omega=d\eta$.
Its part $\eta^{0,1}$ of bidegree $(0,1)$ satisfies $\bar\partial\eta^{0,1}=0$.
Second, there is a distribution $g$ on $B$ with $\bar\partial g=\eta^{0,1}$.
Indeed, we may compute Dolbeault cohomology with currents \cite[Chapter~IV, (6.17)]{Dem}.
Wedging with $dz_1\wedge\cdots\wedge dz_n$ identifies $H^{0,1}(B)$ with $H^{n,1}(B)$.
The latter vanishes by \cite[Chapter~VIII, Theorem~5.6]{Dem} for the trivial line bundle with metric $e^{-\lvert z\rvert^2}$.
Since $\eta$ is real, $\eta^{1,0}=\partial\overline g$, and hence
\[
\widetilde\omega=\partial\bar\partial g+\bar\partial\partial\overline g=\partial\bar\partial(g-\overline g)=dd^c\psi\qquad\text{with }\psi=2\operatorname{Im}g .
\]
Since $\widetilde\omega$ is positive, $\psi$ is given by a plurisubharmonic function on $B$, as in \cite[Chapter~III, Proposition~1.19]{Dem}.
On $B\cap D$, the Laplacian of $\psi$ is smooth, so $\psi$ is equal almost everywhere to a smooth function by elliptic regularity.
Both functions are subharmonic there, so they are equal everywhere on $B\cap D$.
\end{proof}

For \cref{cor:envelope} and for the comparison with the envelope of holomorphy, we use one lemma on Riemann domains.
A \emph{Riemann domain} over $\C^n$ is a connected complex manifold $X$ with a locally biholomorphic map $\pi\colon X\to\C^n$.

\begin{lemma}\label{lem:envelope-inclusion}
Let $\Omega\subset\C^n$ be a pseudoconvex domain and $D\subset\Omega$ a nonempty open set.
Let $(X,\pi)$ be a Riemann domain over $\C^n$, and let $\iota\colon D\to X$ be a holomorphic map such that $\pi\circ\iota$ is the identity of $D$.
Suppose that for every $h\in\cO(\Omega)$ there is $F\in\cO(X)$ with $F\circ\iota=h|_D$.
Then $\pi(X)\subset\Omega$.
\end{lemma}

\begin{proof}
Let $y\in\C^n\setminus\Omega$.
We write $1=\sum_j(z_j-y_j)a_j$ on $\Omega$ with $a_1,\dots,a_n\in\cO(\Omega)$.
This identity extends to $X$, and it would give $1=0$ at a point of $X$ over $y$.

To find the functions $a_j$, let $\delta_\Omega(z)$ be the distance from $z\in\Omega$ to $\C^n\setminus\Omega$.
Since $\Omega$ is pseudoconvex, the function
\[
v(z)=(n+1)\bigl(\log(1+\lvert z\rvert^2)-2\log\delta_\Omega(z)\bigr)
\]
is plurisubharmonic on $\Omega$ \cite[Chapter~I, Theorem~7.2]{Dem}.
Since $\delta_\Omega(z)\le\lvert z-y\rvert$, we have
\[
\int_\Omega\lvert z-y\rvert^{-2(n+1)}e^{-v}\,dV\le\int_{\C^n}(1+\lvert z\rvert^2)^{-n-1}\,dV<\infty .
\]
The pseudoconvex domain $\Omega$ admits a complete K\"ahler metric \cite[Chapter~VIII, Theorem~5.2]{Dem}.
As in the proof of \cite[Chapter~VIII, Theorem~9.11]{Dem}, Skoda's division theorem \cite[Chapter~VIII, Theorem~9.10]{Dem}, applied to the constant function $1$, the generators $z_j-y_j$ and the weight $v$, gives $a_1,\dots,a_n$.

Let $A_j\in\cO(X)$ with $A_j\circ\iota=a_j|_D$, and let $\pi_j$ be the components of $\pi$.
The holomorphic function $\sum_j(\pi_j-y_j)A_j-1$ vanishes on $\iota(D)$.
This set is open, because $\pi$ is locally biholomorphic and $\pi\circ\iota$ is the identity.
Since $X$ is connected, the function vanishes on $X$, and hence $\pi$ does not take the value $y$.
\end{proof}

\begin{proof}[Proof of \cref{cor:envelope}]
Let $\omega$ be a complete K\"ahler form on $D$, and let $G$ be the domain of \cref{def:ambient} for $\omega$.
It is pseudoconvex by \cref{thm:ambient}, and every holomorphic function on $D$ extends to $G$ by \cref{lem:hol-extension}.

Let $G'\supset D$ be a pseudoconvex domain in $\C^n$.
For every $h\in\cO(G')$, the function $h|_D$ extends to $G$, so \cref{lem:envelope-inclusion} with $\Omega=G'$ and $X=G$ gives $G\subset G'$.
If every holomorphic function on $D$ extends to $G'$, then the lemma with $\Omega=G$ and $X=G'$ gives $G'\subset G$.
This proves existence and uniqueness, and it shows that $G$ does not depend on $\omega$.

If $G'$ has the properties in \cref{thm:ambient} for some complete K\"ahler form on $D$, then it is one of the open sets in \cref{def:ambient} for this form, so $G'\subset G$. Since $G'$ is pseudoconvex, $G\subset G'$ by the previous paragraph, and hence $G'=G$.
If $D$ is pseudoconvex, then $G'=D$ gives $G=D$.
Conversely, if $G=D$, then $D$ is pseudoconvex because $G$ is.
\end{proof}

\begin{remark}\label{rem:minimal}
The proof shows that $G$ is the smallest pseudoconvex domain in $\C^n$ that contains $D$.
\end{remark}

The domain $G$ is also the envelope of holomorphy of $D$.
Indeed, consider the Riemann domains $(X,\pi)$ over $\C^n$ with a holomorphic map $\iota\colon D\to X$ such that $\pi\circ\iota$ is the identity of $D$ and every holomorphic function on $D$ is $F\circ\iota$ for some $F\in\cO(X)$.
The envelope of holomorphy is the one to which all others map, compatibly with the maps $\pi$ and $\iota$ \cite[Section~2]{JP13}.
The domain $G$ is one of them by \cref{lem:hol-extension}, and $\pi(X)\subset G$ for each of them by \cref{lem:envelope-inclusion}, so $\pi$ is the required map from $X$ to $G$.
\section{Proof of the extension theorem}\label{sec:extension}

We extend the function $f$ of \cref{thm:extension} from $D\cap H$ to $G\cap H$ without changing its norm, and then apply the theorem of Ohsawa and Takegoshi on $G$.
Since $H$ is arbitrary, $G\cap H$ can have connected components that do not meet $D$, and there we extend $f$ by zero.

\begin{lemma}\label{lem:continuation}
Let $D$, $\omega$ and $G$ be as in \cref{thm:ambient}, let $\varphi\in\PSH(D)$, and let $\widehat\varphi\in\PSH(G)$ be its extension.
Let $H\subset\C^n$ be a complex affine subspace of positive dimension that meets $D$.
Then for every $f\in\cO(D\cap H)$ with $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$ there is $\widehat f\in\cO(G\cap H)$ with $\widehat f=f$ on $D\cap H$ and
\begin{equation}\label{eq:continuation-norm}
\int_{G\cap H}\lvert\widehat f\rvert^2e^{-\widehat\varphi}\,dV_H=\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H .
\end{equation}
\end{lemma}

\begin{proof}
Put $X=D\cap H$, and let $Y$ be the closure of $X$ in $G\cap H$.
We shall see that $Y$ is the union of the connected components of $G\cap H$ that meet $D$.
We show with the potentials of \cref{thm:ambient}~\ref{it:amb-current} that $\omega|_X$ has finite mass near each point of $Y$, and we apply \cref{lem:cutoff}~\ref{it:cutoff-extension} on $H$.

Let $x\in Y$, and choose open balls $B$ and $B'$ in $\C^n$ centred at $x$ with $\overline{B'}\subset B\subset G$.
Let $\psi$ be the plurisubharmonic function on $B$ from \cref{thm:ambient}~\ref{it:amb-current}.
It is smooth, and hence finite, on the nonempty set $B'\cap X$, so its restriction to the ball $B\cap H$ of $H$ is plurisubharmonic and not identically $-\infty$.
The trace measure of $dd^c(\psi|_{B\cap H})$ is therefore finite on the compact subset $\overline{B'}\cap H$ of $B\cap H$.
On $B\cap X$, this current is the restriction of $\omega$.
Hence $\omega|_X$ has finite trace mass on $B'\cap X$.
It is complete on each connected component of $X$ (\cref{rem:restricted-complete}), so \cref{lem:cutoff}~\ref{it:cutoff-extension} applies to $X$ and to the ball $B'\cap H$ of $H$.

It shows first that $(B'\cap H)\setminus X$ has measure zero, so $B'\cap H\subset Y$.
Hence $Y$ is open and closed in $G\cap H$.
Countably many of the balls $B'\cap H$ cover $Y$, so $Y\setminus X$ has measure zero.

The function $\widehat\varphi$ is bounded above on the compact set $\overline{B'}$, so $f\in L^2(B'\cap X)$.
By \cref{lem:cutoff}~\ref{it:cutoff-extension}, $f$ extends from $B'\cap X$ to a holomorphic function on $B'\cap H$.
These extensions agree on overlaps, because $X$ is dense in $Y$.
They define $\widehat f$ on $Y$, and we put $\widehat f=0$ on $(G\cap H)\setminus Y$.

On $(G\cap H)\setminus Y$, the integrand on the left of \eqref{eq:continuation-norm} is $0$, also where $\widehat\varphi=-\infty$, by the convention of \cref{sec:introduction}.
Since $Y\setminus X$ has measure zero, this proves \eqref{eq:continuation-norm}.
\end{proof}

\begin{proof}[Proof of \cref{thm:extension}]
If $D\cap H=\varnothing$, then $F=0$ satisfies \eqref{eq:extension}.
Let $H$ meet $D$.
If $n=1$, then $D$ is pseudoconvex, as is every domain in $\C$, and the theorem is \cref{fact:ot}.

Let $n\ge2$, let $G$ be the domain of \cref{thm:ambient} for a complete K\"ahler form on $D$, and let $\widehat\varphi\in\PSH(G)$ be the extension of $\varphi$.
Since $D\subset G\subset\overline D$, the domain $G$ is bounded and has the same diameter as $D$.
If $H$ is a point, then $G\cap H=D\cap H$, and we put $\widehat f=f$.
Otherwise, let $\widehat f\in\cO(G\cap H)$ be the function of \cref{lem:continuation}.
In both cases, \eqref{eq:continuation-norm} holds, and its right side is finite.

We apply \cref{fact:ot} to the bounded pseudoconvex domain $G$, the subspace $H$, the weight $\widehat\varphi$ and the function $\widehat f$.
The weight may be identically $-\infty$ on components of $G\cap H$ (\cref{rem:ot-convention}).
This gives a holomorphic function $\widehat F$ on $G$ with $\widehat F=\widehat f$ on $G\cap H$ and
\[
\int_G\lvert\widehat F\rvert^2e^{-\widehat\varphi}\,dV\le C\int_{G\cap H}\lvert\widehat f\rvert^2e^{-\widehat\varphi}\,dV_H ,
\]
where $C$ depends only on $k$ and on the diameter of $D$.
Let $F$ be the restriction of $\widehat F$ to $D$.
Then $F=f$ on $D\cap H$, and \eqref{eq:extension} holds because $\widehat\varphi=\varphi$ on $D$ and $D\subset G$.
\end{proof}

\begin{remark}\label{rem:transfer}
The proof replaces the data $(\varphi,f)$ on $D$ by the data $(\widehat\varphi,\widehat f)$ on $G$ without changing either integral in \eqref{eq:extension}.
Hence an estimate of the form \eqref{eq:extension} on $G$, for $H$ and the weight $\widehat\varphi$, gives \eqref{eq:extension} on $D$ with the same constant.
For example, let $n\ge2$, $D\subset\{\lvert z_n\rvert<1\}$ and $H=\{z_n=0\}$.
Then $G\subset\{\lvert z_n\rvert<1\}$ by \cref{rem:minimal}, so the disc case of a theorem of B\l ocki \cite[Theorem~1]{Bl13}, for which Chen \cite{Ch26} gave a short proof, gives \eqref{eq:extension} with the sharp constant $C=\pi$.
\end{remark}

\subsection{The Bergman space}\label{subsec:consequences}

We compare the Bergman spaces of $D$ and $G$.
For a bounded domain $\Omega\subset\C^n$, let $A^2(\Omega)$ be the Hilbert space of holomorphic functions in $L^2(\Omega)$, and let $K_\Omega(z,w)$ be its reproducing kernel, the Bergman kernel.

\begin{corollary}\label{cor:bergman}
Let $D\subset\C^n$, $n\ge2$, be a bounded complete K\"ahler domain, and let $G$ be the domain of \cref{cor:envelope}.
Then the restriction of functions from $G$ to $D$ is an isometry of $A^2(G)$ onto $A^2(D)$, and $K_D=K_G$ on $D\times D$.
\end{corollary}

\begin{proof}
The set $G\setminus D$ is pluripolar by \cref{thm:ambient}~\ref{it:amb-pluripolar}, so it has measure zero.
Every $h\in A^2(D)$ extends to a unique holomorphic function on $G$ by \cref{cor:envelope}, and the extension has the same $L^2$ norm.
This proves the first assertion.
Let $w\in D$.
The restriction of $K_G(\cdot,w)$ to $D$ belongs to $A^2(D)$, and it reproduces the value at $w$ of every function in $A^2(D)$, because the integrals over $D$ and $G$ are equal.
Hence it is $K_D(\cdot,w)$.
\end{proof}

\begin{remark}\label{rem:bergman}
By \cref{cor:bergman}, the Bergman metric of $D$, with the form $dd^c\log K_D(z,z)$, is the restriction of the Bergman metric of $G$.
Let $G\ne D$.
Then every function in $A^2(D)$ extends holomorphically to the larger domain $G$, so $D$ is not an $L^2_h$-domain of holomorphy in the sense of Pflug and Zwonek \cite{PZ02}.
Moreover, the Bergman metric of $D$ is not complete: $D$ is not pseudoconvex by \cref{cor:envelope}, and every bounded domain with a complete Bergman metric is pseudoconvex by a theorem of Bremermann \cite{Br55} (see \cite[p.~2]{JPZ}).
\end{remark}
\section{Examples}\label{sec:examples}
\Cref{ex:slit} shows that \cref{thm:extension} fails without a complete K\"ahler metric, and \cref{ex:cusp,ex:positive-volume} show how far $D$, $G$ and $U=\interior\overline D$ can lie apart (\cref{tab:examples}).
We write $z$, $w$ for the first two coordinates of $\C^n$ and $t\in\C^{n-2}$ for the others.

\begin{table}[ht]
\centering
\caption{The examples. The sets $A$ and $Z$ are defined in the construction for \cref{ex:positive-volume}.}\label{tab:examples}
\small
\begin{tabular}{@{}llllp{0.26\linewidth}@{}}
\toprule
Example & $D$ & $U\setminus D$ & $G$ & What it shows\\
\midrule
\ref{ex:slit} & $\Delta^2\setminus([-r,r]\times\{0\})$ & $[-r,r]\times\{0\}$ & not defined & \raggedright Without a complete K\"ahler metric, extension can fail although $U\setminus D$ is compact and pluripolar.\tabularnewline
\addlinespace
\ref{ex:cusp} & $(\Delta\setminus\{0\})\times\Delta$ & $\{0\}\times\Delta$ & $D$ & \raggedright The extension of $\omega$ by zero can be closed on a larger set than $G$.\tabularnewline
\addlinespace
\ref{ex:positive-volume} & $((\Delta\setminus A)\times\Delta^{n-1})\setminus Z$ & $(A\times\Delta^{n-1})\cup Z$ & $(\Delta\setminus A)\times\Delta^{n-1}$ & \raggedright $G\setminus D$ can have positive $(2n-2)$-dimensional Hausdorff measure, and $U\setminus G$ positive volume.\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\begin{example}[a slit in a complex line]\label{ex:slit}
Let $0<r<1$, $D=\Delta^2\setminus([-r,r]\times\{0\})$ and $H=\{w=0\}$.
Then $U=\Delta^2$, and $U\setminus D$ is compact and is contained in the complex line $H$, so it is pluripolar.
On $D\cap H$, which we identify with $\Delta\setminus[-r,r]$, consider
\[
f(z)=\frac1{z+r}\sqrt{\frac{z+r}{z-r}}
\]
with the principal branch of the square root.
The quotient $(z+r)/(z-r)$ is a real number $\le0$ only for $z\in[-r,r)$, so $f$ is holomorphic on $D\cap H$.
It satisfies
\begin{equation}\label{eq:slit}
(z^2-r^2)f(z)^2=1 .
\end{equation}
Hence $\lvert f\rvert^2=\lvert z-r\rvert^{-1}\lvert z+r\rvert^{-1}$.
This function is integrable on $\Delta$, because $\lvert z\mp r\rvert^{-1}$ is locally integrable in the plane.

Suppose that $f$ is the restriction of some $F\in\cO(D)$.
Since $[-r,r]\times\{0\}$ is a compact subset of $\Delta^2$ with connected complement, $F$ extends to a holomorphic function on $\Delta^2$ by Hartogs' theorem.
By \eqref{eq:slit} and continuity, $(z^2-r^2)F(z,0)^2=1$ for all $z\in\Delta$.
For $z=r$ this reads $0=1$, a contradiction.
Thus $f$ has no holomorphic extension to $D$, with or without an estimate.
By \cref{thm:extension} with $\varphi=0$, the domain $D$ admits no complete K\"ahler metric.
\end{example}

The metric of \cref{ex:cusp} comes from the following lemma.

\begin{lemma}\label{lem:pole-metric}
Let $\Omega\subset\C^n$ be a domain with a complete K\"ahler form $\omega_0$, and let $\psi<0$ be a plurisubharmonic function on $\Omega$ with $\psi\not\equiv-\infty$.
Suppose that $\{\psi=-\infty\}$ is relatively closed in $\Omega$ and that $\psi$ is smooth on its complement $\Omega'$ in $\Omega$.
Put $\rho=-\log(-\psi)$.
Then $\Omega'$ is a domain, $\rho$ is plurisubharmonic on $\Omega$, and $\omega_0+dd^c\rho$ is a complete K\"ahler form on $\Omega'$.
\end{lemma}

\begin{proof}
A closed pluripolar set does not disconnect a domain \cite[Chapter~I, Corollary~5.26]{Dem}, so $\Omega'$ is a domain.
The function $s\mapsto-\log(-s)$ is convex and increasing on $(-\infty,0)$ and tends to $-\infty$ as $s\to-\infty$.
Hence $\rho$, with the value $-\infty$ where $\psi=-\infty$, is plurisubharmonic.
On $\Omega'$ we have $d\rho=(-\psi)^{-1}d\psi$ and
\begin{equation}\label{eq:rho-gradient}
dd^c\rho=\frac{dd^c\psi}{-\psi}+\frac{d\psi\wedge d^c\psi}{\psi^2}\ge d\rho\wedge d^c\rho .
\end{equation}
Thus $\omega=\omega_0+dd^c\rho$ is a K\"ahler form on $\Omega'$ with $\omega\ge\omega_0$ and $\omega\ge d\rho\wedge d^c\rho$.
By \eqref{eq:gradient-levi}, the second inequality gives $d\rho(X)^2\le2\,\omega(X,JX)$ for every real tangent vector $X$.
Hence $\rho$ is Lipschitz with constant $\sqrt2$ for the distance of $\omega$.

Let $Q\subset\Omega'$ be a ball for the distance of $\omega$.
Since $\omega\ge\omega_0$ and $\omega_0$ is complete, $Q$ is contained in a compact subset $K$ of $\Omega$ by the Hopf--Rinow theorem \cite[Chapter~VIII, Lemma~2.2]{Dem}.
Since $\rho$ is Lipschitz, $Q$ is also contained in $\{\rho\ge c\}$ for some $c\in\R$.
This set is relatively closed in $\Omega$, because $\rho$ is upper semicontinuous, and it is contained in $\Omega'$.
So $Q$ is contained in the compact subset $K\cap\{\rho\ge c\}$ of $\Omega'$.
Every Cauchy sequence for the distance of $\omega$ lies in such a ball, so it converges in $\Omega'$, and $\omega$ is complete.
\end{proof}

\begin{example}[a cusp along a complex line]\label{ex:cusp}
Let $D=(\Delta\setminus\{0\})\times\Delta\subset\C^2$, so that $U=\Delta^2$ and $U\setminus D=\{0\}\times\Delta$.
Let $\omega_0$ be the Poincar\'e form of $\Delta^2$, that is, the sum of the pullbacks of the Poincar\'e forms of the two factors.
Apply \cref{lem:pole-metric} on $\Omega=\Delta^2$ to $\psi=\log\lvert z\rvert^2-1$, which is negative and plurisubharmonic and is pluriharmonic on $D$.
With $\rho=-\log(-\psi)$ we obtain a complete K\"ahler form on $D$, and by \eqref{eq:rho-gradient} it is
\[
\omega=\omega_0+dd^c\rho=\omega_0+\frac{i\,dz\wedge d\bar z}{\lvert z\rvert^2\,(1-\log\lvert z\rvert^2)^2} .
\]
The coefficient of the second term is locally integrable on $\Delta^2$, since the substitution $s=-\log\lvert z\rvert$ gives
\[
\int_{\{\lvert z\rvert<1\}}\frac{dV(z)}{\lvert z\rvert^2(1-\log\lvert z\rvert^2)^2}=2\pi\int_0^\infty\frac{ds}{(1+2s)^2}=\pi .
\]
This coefficient does not depend on $w$, and the exterior products of $dz$ and of $d\bar z$ with $dz\wedge d\bar z$ vanish.
Hence the extension of $\omega$ by zero is a closed positive current on all of $\Delta^2$.

Nevertheless, $D$ is pseudoconvex as a product of planar domains, so $G=D$ by \cref{cor:envelope}.
Condition \ref{it:def-current} of \cref{def:ambient} holds here on all of $U$, but condition \ref{it:def-psh} fails near every point of $\{0\}\times\Delta$.
Indeed, the plurisubharmonic function $-\log\lvert z\rvert$ on $D$ is not bounded above near such a point.
\end{example}

\begin{example}[a graph over a set of positive area]\label{ex:positive-volume}
For every $n\ge2$ there is a bounded complete K\"ahler domain $D\subset\C^n$ with $U=\interior\overline D=\Delta^n$ such that the domain $G$ of \cref{cor:envelope} has the following properties, where $\cH^{2n-2}$ is the $(2n-2)$-dimensional Hausdorff measure.
\begin{enumerate}
\item\label{it:pv-volume} The set $U\setminus G$ has positive volume.
\item\label{it:pv-thin} We have $\cH^{2n-2}(G\setminus D)>0$. By \cref{rem:minimal}, the same holds for every pseudoconvex domain $G'\supset D$ in place of $G$.
\end{enumerate}
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,line cap=butt]
  \draw (0,0) circle (1.9);
  \foreach \o in {-1.35,0.55}
    \foreach \a/\b in {0/0.14,0.2/0.34,0.46/0.6,0.66/0.8}
      \foreach \c/\d in {0/0.14,0.2/0.34,0.46/0.6,0.66/0.8}
        \fill (\o+\a,-0.4+\c) rectangle (\o+\b,-0.4+\d);
  \node[below] at (-0.95,-0.45) {$A$};
  \node[below] at (0.95,-0.45) {$K$};
  \node at (0,1.35) {$\Delta$};
  \node[below] at (0,-2.0) {$z$-disc};
  \begin{scope}[shift={(5.6,0)}]
    \foreach \a/\b in {0/0.14,0.2/0.34,0.46/0.6,0.66/0.8}
      \fill[black!35] (-1.35+\a,-1.9) rectangle (-1.35+\b,1.9);
    \draw (-1.9,-1.9) rectangle (1.9,1.9);
    \draw[dashed] (-1.9,1.425) -- (1.9,1.425);
    \draw[dashed] (-1.9,-1.425) -- (1.9,-1.425);
    \node[right] at (1.95,1.425) {$\lvert w\rvert=\tfrac34$};
    \draw[line width=1.8pt] (0.55,-0.12) -- (0.69,0.02);
    \draw[line width=1.8pt] (0.75,0.10) -- (0.89,0.16);
    \draw[line width=1.8pt] (1.01,0.24) -- (1.15,0.14);
    \draw[line width=1.8pt] (1.21,0.06) -- (1.35,0.20);
    \node[above] at (0.95,0.3) {$\Gamma$};
    \node[above] at (-0.95,1.9) {$A\times\Delta$};
    \draw[->] (-1.9,-2.2) -- (1.9,-2.2) node[right] {$z$};
    \draw[->] (-2.2,-1.9) -- (-2.2,1.9) node[left] {$w$};
  \end{scope}
\end{tikzpicture}
\caption{The construction for \cref{ex:positive-volume} with $n=2$ (schematic).
Left: the sets $A$ and $K$.
Right: the domain $D$ is the bidisc without the grey set $A\times\Delta$ and without the graph $\Gamma$ over $K$.
The proof integrates over the circles $\lvert w\rvert=\tfrac34$ (dashed), which do not meet $\Gamma$.}\label{fig:positive-volume}
\end{figure}

\begin{proof}[Construction and proof]
The domain is a polydisc from which two sets are removed (\cref{fig:positive-volume}).
One is a union of fibres $\{a\}\times\Delta^{n-1}$, and its complement is pseudoconvex.
The other is a graph over a set without interior points, and the Cauchy integral formula extends every holomorphic function across it.

\emph{The two removed sets.}
Let $T\subset[-1/16,1/16]$ be a compact set of positive length without interior points, for instance a rescaled Smith--Volterra--Cantor set.
Put
\[
A=-\tfrac12+T+iT,\qquad K=\tfrac12+T+iT .
\]
These sets are disjoint compact subsets of $\Delta$ with positive area and empty interior.
The set $\Delta\setminus A$ is connected.
Indeed, if $z\in\Delta\setminus A$, then the real part or the imaginary part of $z+\tfrac12$ is not in $T$.
Hence the vertical or the horizontal line through $z$ does not meet $A$.
It joins $z$ in $\Delta\setminus A$ to the annulus $\{\tfrac34<\lvert z\rvert<1\}$, which is connected and does not meet $A$.

By a theorem of Edlund \cite[Theorem~3, p.~76]{Ed04}, there is a continuous function $g$ on $K$ whose graph
\[
\Gamma=\{(z,g(z)):z\in K\}
\]
is equal to $\{v=-\infty\}$ for a plurisubharmonic function $v$ on $\C^2$.
Since $g$ is bounded, we may replace $g$ by $\varepsilon g$ and $v(z,w)$ by $v(z,w/\varepsilon)$ for a small $\varepsilon>0$ and assume $\lvert g\rvert<1/4$.
Put
\[
G_0=(\Delta\setminus A)\times\Delta^{n-1},\qquad Z=\Gamma\times\Delta^{n-2},\qquad D=G_0\setminus Z ,
\]
where the factor $\Delta^{n-2}$ is omitted for $n=2$.
The set $Z$ is relatively closed in $G_0$, because $\Gamma$ is compact and is contained in $(\Delta\setminus A)\times\Delta$.

\emph{The metric.}
The domain $G_0$ is pseudoconvex as a product of planar domains, and $Z=\{(z,w,t)\in G_0:v(z,w)=-\infty\}$ is a relatively closed complete pluripolar subset of $G_0$.
By a theorem of Xieping Wang \cite[Theorem~5.1]{XW23}, which rests on a theorem of Col\c{t}oiu \cite{Co90}, $D=G_0\setminus Z$ admits a complete K\"ahler metric.
It is connected, because a closed pluripolar set does not disconnect a domain \cite[Chapter~I, Corollary~5.26]{Dem}.

\emph{The interior of $\overline D$.}
The set $\Delta^n\setminus D=(A\times\Delta^{n-1})\cup Z$ has empty interior, since $A$ has empty interior and $Z$ contains at most one point of each $w$-disc.
Thus $\overline D=\overline{\Delta^n}$ and $U=\Delta^n$.

\emph{Proof of \ref{it:pv-volume} and \ref{it:pv-thin}.}
We first show that $G=G_0$.
Let $h\in\cO(D)$.
For $(z,w,t)\in G_0$ with $\lvert w\rvert<3/4$ put
\[
\widehat h(z,w,t)=\frac1{2\pi i}\int_{\lvert\zeta\rvert=3/4}\frac{h(z,\zeta,t)}{\zeta-w}\,d\zeta .
\]
The integrand is defined, because $\lvert g\rvert<1/4$, and $\widehat h$ is holomorphic.
If $z\notin K$, then $h(z,\cdot,t)$ is holomorphic on $\Delta$, and $\widehat h(z,w,t)=h(z,w,t)$ by Cauchy's formula.
Since $K$ has empty interior, such points are dense, so $\widehat h=h$ at all points of $D$ with $\lvert w\rvert<3/4$.
Therefore $h$ and $\widehat h$ together define a holomorphic function on $G_0$ that extends $h$.
Since $G_0$ is pseudoconvex, $G=G_0$ by \cref{cor:envelope}.

Hence $G\setminus D=Z$ and $U\setminus G=A\times\Delta^{n-1}$.
The second set has positive volume, which proves \ref{it:pv-volume}.

The projection $(z,w,t)\mapsto(z,t)$ is Lipschitz and maps $Z$ onto $K\times\Delta^{n-2}$, which has positive $(2n-2)$-dimensional Lebesgue measure.
Hence $\cH^{2n-2}(Z)>0$, which proves \ref{it:pv-thin}.
\end{proof}

\begin{remark}\label{rem:not-complete}
In \cref{thm:ambient}~\ref{it:amb-pluripolar}, ``pluripolar'' cannot be replaced by ``complete pluripolar''.
The example is due to Diederich and Forn\ae ss \cite[Theorems~2 and~3, p.~494]{DF84}.
Let $\mathbb{B}^2$ be the open unit ball of $\C^2$.
They constructed a holomorphic map $f\colon\mathbb{B}^2\to\C^3$ that is smooth on $\overline{\mathbb{B}^2}$, such that for the graph of $f$ over the unit sphere,
\[
A=\{(z,f(z)):\lvert z\rvert=1\}\subset\C^5 ,
\]
and an open ball $B\subset\C^5$ with centre $0$ that contains $A$, the domain $D=B\setminus A$ admits a complete K\"ahler metric, and they showed that $A$ is not complete pluripolar.
We recall why $G\setminus D=A$ and why $A$ is not complete pluripolar.

The set $A$ is a compact smooth submanifold of real dimension three of $\C^5$, so $D$ is connected and every holomorphic function on $D$ extends to $B$ by Hartogs' theorem.
Hence $G=B$ by \cref{cor:envelope}, and $G\setminus D=A$.

The set $A$ is the boundary of the complex surface $\{(z,f(z)):\lvert z\rvert<1\}$.
Suppose that $v$ is a plurisubharmonic function on an open set $O$ that meets $A$, with $A\cap O=\{v=-\infty\}$.
Put $h(z)=(z,f(z))$.
Choose a point $z_0$ of the unit sphere with $h(z_0)\in O$, and a complex line close to the complex tangent line of the sphere at $z_0$ that cuts from $\mathbb{B}^2$ a disc $\delta$ so small that $h(\overline\delta)\subset O$.
Then $h(\partial\delta)\subset A$ and $h(\delta)\cap A=\varnothing$.
The function $v\circ h$ is subharmonic on $\delta$, and it tends to $-\infty$ at every point of $\partial\delta$, because $v$ is upper semicontinuous and equal to $-\infty$ on $h(\partial\delta)$.
By the maximum principle, $v\circ h=-\infty$ on $\delta$, which contradicts $h(\delta)\cap A=\varnothing$.
\end{remark}
\appendix
\section{Formalization}\label{sec:formalization}

\Cref{thm:extension,thm:ambient} and \cref{cor:envelope} are proved in Lean~4 with Mathlib, in the public repository \cite{LeanRepo}.
The final statements are in the file \texttt{KahlerExtension/MainTheorems.lean}.
The theorems for \cref{fact:ot} and the first two theorems on the punctured ball are in other files of the library.
\Cref{tab:lean} matches the formal theorems with the statements of this paper.
The names are in the namespace \texttt{KahlerExtension.IsBoundedCompleteKahlerDomain}, except for the second and the last row, where the namespace is \texttt{KahlerExtension}.

\begin{table}[ht]
\centering
\caption{The formalized statements.}\label{tab:lean}
\footnotesize
\begin{tabular}{@{}p{0.42\linewidth}p{0.54\linewidth}@{}}
\toprule
Statement & Lean theorems\\
\midrule
\Cref{thm:extension} & \texttt{hasExtensionEstimate}\tabularnewline
\addlinespace
\Cref{fact:ot} & \raggedright\texttt{IsOhsawaTakegoshiBound.of\_regularHyperplane}, \texttt{hasRegularHyperplaneExtension\_one}\tabularnewline
\addlinespace
\Cref{thm:ambient} & \raggedright\texttt{exists\_ambientDomain}, \texttt{ambientRegion\_spec}\tabularnewline
\addlinespace
\Cref{cor:envelope} & \raggedright\texttt{existsUnique\_envelope}, \texttt{eq\_ambientRegion\_of\_extendsHolomorphic}, \texttt{eq\_ambientRegion\_of\_extendsPSH}, \texttt{ambientRegion\_congr}, \texttt{isPseudoconvex\_iff\_ambientRegion\_eq}\tabularnewline
\addlinespace
\raggedright The universal property of $G$ among Riemann domains (after \cref{rem:minimal}) & \raggedright\texttt{ambientRegion\_isExtension}, \texttt{existsUnique\_map\_ambientRegion}\tabularnewline
\addlinespace
\raggedright The punctured unit ball satisfies the hypotheses; in $\C^2$ it is not pseudoconvex, and $G$ is the unit ball & \raggedright\texttt{isBoundedCompleteKahlerDomain\_puncturedBall}, \texttt{not\_isPseudoconvex\_puncturedBall}, \texttt{ambientRegion\_puncturedBall}\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\emph{Hypotheses.}
The predicate \texttt{IsBoundedCompleteKahlerDomain D A} says that $D$ is a bounded domain in a finite-dimensional complex inner product space $E$ and that the operator field $A$ represents a complete K\"ahler form on $D$.
The form is smooth, positive definite and closed, and its path distance on $D$ is complete.
The formal versions of \cref{thm:extension,thm:ambient} and of the existence in \cref{cor:envelope} have no other hypotheses, apart from $\dim E\ge2$ in \cref{thm:ambient}.
\Cref{fact:ot} is the first theorem in its row of \cref{tab:lean} applied to the second.
The formal statement of \cref{thm:extension} has the constant $C=(16\pi\max(1,\operatorname{diam}D)^2)^k$ and also covers the trivial case $k=0$.
The subspace $H$ is the image of an affine isometry, the weight takes values in $[-\infty,\infty)$, and the integrals are those of \eqref{eq:extension} with the convention stated before \cref{thm:extension}.
In \cref{thm:ambient}~\ref{it:amb-current}, positivity is stated for test functions with compact support in $G$, closedness is stated locally in $G$, and the equation $\widetilde\omega=dd^c\psi$ is stated in the sense of distributions.

\emph{External results.}
The proofs use Mathlib and parts of the libraries PaperLib and TauCeti; the repository contains pruned copies of these parts and names their sources.
From these libraries we use H\"ormander's $L^2$ theorem for the $\bar\partial$-equation on pseudoconvex domains, the solution of the additive Cousin problem, the solution of the $\bar\partial$-equation on convex open sets, and Weyl's lemma.
\Cref{fact:ot} is proved in the formalization and is not a hypothesis.
For hyperplanes, the formal proof follows the argument of Chen \cite{Ch26}, and the general case follows by induction on the codimension.
The files contain no \texttt{sorry}, and the theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
They are written for Lean v4.37.0.

\emph{Not formalized.}
\Cref{cor:bergman}, \cref{rem:bergman}, the example with the sharp constant in \cref{rem:transfer} and the results of \cref{sec:examples} are not formalized.
The formal counterpart of the first part of \cref{rem:transfer} is the theorem \texttt{IsFormDistance.extension\_of\_closure\_cost}; the conditional theorem \texttt{hasExtensionEstimate\_of\_bound} takes the estimate of \cref{fact:ot} as a hypothesis and gives \cref{thm:extension} with the same constant.

\end{document}